\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=14pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor}
\definecolor{ink}{RGB}{19,52,76}
\definecolor{link}{RGB}{9,88,100}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Optimal Lattice Quantizers at Large Exponents},
  pdfauthor={Jianwei Li},
  pdfsubject={Geometry of numbers and lattice quantization},
  pdfkeywords={Lattice quantization, sphere coverings, Voronoi cells, stationary lattices}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\E}{\mathbb E}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Lc}{\mathsf L_6^c}

\theoremstyle{remark}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\dd}{\,\mathrm d}
\title{Optimal Lattice Quantizers at Large Exponents}
\author{Jianwei Li}
\newcommand{\authoremail}{lijianweithu@gmail.com}
\date{1 January 2027}

\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \vspace*{0.046\textheight}%
  \begin{center}
  {\LARGE\bfseries\color{ink}\@title\par}
  \vspace{8pt}
  {\large\@author\par}
  \vspace{2pt}
  {\small\ttfamily\authoremail\par}
  \vspace{5pt}
  {\small\@date\par}
  \end{center}%
}
\newcommand{\papertoc}{%
  \begingroup\small
  \renewcommand*\l@section[2]{%
    \par\addvspace{.44em}\begingroup\bfseries
    \@dottedtocline{1}{0pt}{2.1em}{##1}{##2}\endgroup}%
  \renewcommand*\l@subsection{\@dottedtocline{2}{2.1em}{3.0em}}%
  \renewcommand*\@dotsep{6}%
  \tableofcontents\par\endgroup}
\makeatother

\begin{document}
\maketitle

\vspace{9pt}
\begin{abstract}
\linespread{1.08}\selectfont
\setlength{\parskip}{0.48em}
Let $M_p$ be the mean $p$th power of the distance to the nearest lattice point. As $p\to\infty$, $M_p^{1/p}$ tends to the covering radius. At fixed covolume, does the lattice that minimizes the covering radius also minimize $M_p$ for all sufficiently large $p$?

In dimensions four and five it does. Up to isometry, $A_4^*$ uniquely minimizes $M_p$ for every real $p\ge280$ and $A_5^*$ for every real $p\ge740$. In each dimension the same lattice uniquely minimizes the uncovered fraction for radii just below the optimal covering radius. Among lattices of Voronoi's first kind in dimension $n\ge2$, $A_n^*$ uniquely minimizes $M_p$ for $p\ge72n(n+1)\log(n+1)$.

In dimension six the minimizer is unique for all sufficiently large $p$ and varies with $p$. It approaches the Vallentin covering lattice with a nonzero displacement of order $1/p$. The minimizer of the uncovered fraction approaches the same lattice along a different curve. We prove that the two tangents are linearly independent and bound the separation of the curves as the parameters vary independently.

A lattice that minimizes $M_p$ for all sufficiently large $p$ must be stationary at every positive order. We give finite tests for this property and classify the lattices that satisfy it through dimension five. In dimension three it suffices to test orders $2$ and $4$. No single order suffices.

\smallskip
\noindent\textit{Keywords.} Lattice quantization, sphere coverings, Voronoi cells, stationary lattices, Delaunay triangulations.\par
\smallskip
\noindent\textit{Mathematics Subject Classification (2020).} Primary 52C17. Secondary 11H06, 52C07.
\end{abstract}

\setcounter{tocdepth}{2}
\clearpage
\pdfbookmark[1]{Contents}{paper.contents}
\papertoc
\clearpage
\section{The two optimization problems}
A lattice quantizer replaces each point by a nearest lattice site. Its worst possible error is the covering radius. We compare two ways to penalize large errors. One minimizes a high moment of the error, the other the probability that it exceeds a given threshold.

Let $L\subset\R^n$ have covolume one and let $V(L)$ be its closed Voronoi cell at the origin. For $p>0$ and $r\ge0$ define
\[
 M_p(L)=\int_{V(L)} |x|^p\,dx,\quad
 U_r(L)=\vol\{x\in V(L): |x|>r\},\quad
 R(L)=\max_{x\in V(L)}|x|.
\]
Let $X$ be the distance from a uniform point of $\R^n/L$ to the origin. Then $M_p=\E X^p$, $U_r=\Pr(X>r)$ and $R=\|X\|_\infty$. Thus $U_r$ is the fraction of space left uncovered by balls of radius $r$ centered at lattice sites. We write $\mu_p=\E X^p$ at arbitrary covolume. We normalize named lattices to unit covolume unless specified otherwise. Uniqueness is always up to isometry.

For each fixed lattice, $M_p^{1/p}\to R$. Does the minimizer itself stabilize as $p\to\infty$? For $U_r$ we ask the same question as $r$ increases to the optimal covering radius.

In dimension three, Barnes and Sloane \cite{BS} proved that the body-centered cubic lattice minimizes $M_2$. Luo \cite{Luo} proves uniqueness for every $p\ge1$. In dimension four the optimum changes with the criterion. The unique minimizer of $M_2$ is $D_4$ \cite{Liu}, whereas the optimal covering is $A_4^*$ \cite{Val,SV}. Our first result gives explicit exponents beyond which the covering lattice minimizes the moment.

\begin{theorem}[Optimality at finite exponents]\label{thm:main}
Let the covolume be one.
\begin{enumerate}
\item In dimension four, $A_4^*$ uniquely minimizes $M_p$ for every $p\ge280$. In dimension five, $A_5^*$ uniquely minimizes $M_p$ for every $p\ge740$.
\item In dimensions four and five the respective lattices also uniquely minimize $U_r$ for all $r$ sufficiently close to the optimal covering radius from below.
\item Among $n$-dimensional lattices of Voronoi's first kind, $A_n^*$ uniquely minimizes $M_p$ for $n\ge2$ and $p\ge72n(n+1)\log(n+1)$.
\end{enumerate}
\end{theorem}

In dimension six both minimizers converge to the optimal covering, but their directions of approach are linearly independent. We measure displacement in the marked trace chart of Section~\ref{sec:general}.

\begin{theorem}[Two distinct limiting directions]\label{thm:6}
Let $L_0=\Lc$ be the optimal six-dimensional covering lattice \cite{Garber} and set $R_0=R(L_0)$. For all sufficiently large finite $p$, $M_p$ has a unique minimizer. Its representative $h_p$ in the marked trace chart at $L_0$ depends real analytically on $p$ and satisfies
\[
 h_p=p^{-1}b+O(p^{-2}),\qquad b\ne0.
\]
These shapes are pairwise distinct for all sufficiently large $p$.

Put $\sigma=1-r^2/R_0^2$. For all sufficiently small $\sigma>0$, $U_r$ has a unique minimizer. Its representative $k_\sigma$ in the same chart extends analytically through $\sigma=0$, with $k_0=0$ and $k'_0\ne0$.

The vectors $b$ and $k'_0$ are linearly independent. There exist $C,\epsilon>0$ such that for $0<2/p<\epsilon$ and $0<\sigma<\epsilon$, chosen independently,
\[
 0.002\sqrt{(2/p)^2+\sigma^2}
 \ \le\ \|h_p-k_\sigma\|_F
 \ \le\ C\sqrt{(2/p)^2+\sigma^2}.
\]
Thus the two minimizers are nonisometric throughout this range.
\end{theorem}

\paragraph{Why the dimension matters.}
Near a unique generic optimal covering, strict convexity gives a unique moment minimizer for large $p$. The symmetries of the covering fix this minimizer. In dimensions four and five they leave only the covering itself. To obtain the explicit bounds in Theorem~\ref{thm:main}, we average over labelings of Voronoi flags and use volumes near deepest points to exclude distant competitors. We use the local covering optima in dimension four \cite{Val} and the certified second-best local covering in dimension five \cite{SV}. The exact transition in dimension four remains open.

In dimension six, three orbits of Delaunay simplices attain the largest circumradius at the covering identified by Garber \cite{Garber}. A deformation can split the three radii. To leading order, $M_p$ weights the changes by exponentials and $U_r$ by truncated powers. These different weights lead to the two tangent equations in Section~\ref{sec:drift}. Appendix~\ref{sec:certificate} verifies the local geometry.

\paragraph{When can the minimizer stabilize?}
A lattice is \emph{stationary} for $M_p$ if all volume-preserving first variations vanish. It is \emph{universally stationary} if this holds for every $p>0$. Stationarity at sufficiently many distinct orders implies universal stationarity (Theorem~\ref{th:propertests}). Any eventual minimizer must therefore be universally stationary. Its normalized shells of relevant vectors are spherical $2$-designs, and its Gram matrix is rational up to scale (Theorem~\ref{thm:rigid}). Rationality alone rules out stabilization in dimension six.

We classify universally stationary lattices in dimensions two through five (Theorems~\ref{th:classified} and~\ref{th:five}). In dimension three, stationarity for $M_2$ leaves four shapes (Theorem~\ref{th:order2station}). Three are the cubic lattices, all universally stationary. The fourth is a triangular lattice summed orthogonally with a line lattice of minimum length $\sqrt{5/6}$ times the planar minimum. This prism fails the $M_4$ test.

Two orders thus suffice. No single order works, since for each $p>0$ exactly one prism aspect ratio is stationary. Other tests use $33$ orders in a progression of step two or any $55$ distinct positive orders.

\section{From covering to finite exponents}\label{sec:general}
When the optimal covering is unique, the minimizers of both problems converge to it. To prove uniqueness of the minimizers themselves we also need a local hypothesis on the cells. A lattice is \emph{generic} if its full-dimensional Delaunay cells are simplices, equivalently if exactly $n$ nonzero lattice inequalities are active at each Voronoi vertex. This condition is open. At a unit-covolume lattice $L_0$ we use the \emph{marked trace chart}
\[
 Q=I+H>0,\quad H=H^T,\quad\tr H=0,\qquad
 L_Q=(\det Q)^{-1/(2n)}Q^{1/2}L_0 .
\]
We work with $H$ before taking the quotient by the stabilizer. On a compact set of determinant-one forms, eigenvalue bounds allow only finitely many integral basis changes between forms in the set. The action is therefore properly discontinuous. In a sufficiently small chart only the stabilizer can identify two representatives.

\begin{lemma}\label{lem:compact}
For $p>0$, $r\ge0$ and $R=R(L)$,
\[
 \frac{R^p}{\binom{p+n}{n}}\le M_p(L)\le R^p,\qquad
 U_r(L)\ge (1-r/R)_+^n .
\]
Each sublevel set of $R$ on unit-covolume shapes is compact. If $L_0$ is the unique optimal covering lattice, minimizers of $M_p$ tend to $L_0$ as $p\to\infty$, and minimizers of $U_r$ tend to $L_0$ as $r\uparrow R(L_0)$.
\end{lemma}
\begin{proof}
Let $z$ be a deepest point. For $0\le r<R$, the translate $z+(1-r/R)V(L)$ projects injectively to the torus up to a null set. Its interior lies at distance greater than $r$ from $L$ by the triangle inequality. Taking volumes gives the lower bound for $U_r$. Integrating against $pr^{p-1}$ gives the lower bound for $M_p$, with $\binom{p+n}{n}=\prod_{j=1}^n(1+p/j)$.

A shortest pair of opposite vectors of length $\ell$ confines the cell to a slab of width $\ell$. Thus $1\le \ell\,\vol(B^{n-1}_1)R^{n-1}$, and Mahler compactness applies. On a marked fundamental domain, integration of powers of the distance function gives continuity of the moments. Taking the maximum gives continuity of the radius. For $U_r$ we also use that spheres have measure zero.

The bounds give compact sublevel sets for $M_p$ and, below $1$, for $U_r$. Since $U_r(L_0)\to0$ as $r\uparrow R(L_0)$, both minima are attained in the stated ranges. Comparing moment minimizers with $L_0$ gives $R\to R(L_0)$ since $\binom{p+n}{n}^{1/p}\to1$. For minimizers of $U_r$, use $(1-r/R)_+^n\le U_r(L_0)$. Compactness and uniqueness give convergence of the shapes.
\end{proof}

To compare nearby cells, we change coordinates so that their facet normals stay fixed. Write $y=Qx$, where $x$ is measured in the undeformed space. The Voronoi cell and squared distance become
\begin{equation}\label{eq:dual}
 P_Q=\{y:2y\cdot v\le v^TQv\ \ (v\in L_0)\},\qquad
 G(Q,y)=\frac{y^TQ^{-1}y}{(\det Q)^{1/n}}.
\end{equation}
The probability element is $dy/\det Q$. A basis and its negatives bound $P_Q$ uniformly near $I$, leaving only finitely many relevant inequalities. At a generic lattice the incidences persist under small perturbations. Solving the active equations then makes each vertex linear in $Q$, as is the average of the vertices of each face.

\begin{theorem}\label{thm:generic}
Suppose the optimal covering lattice $L_0$ is unique and generic. For all sufficiently large $p$, $M_p$ has a unique minimizer depending real analytically on $p$ in the local chart. For $r$ sufficiently close to $R(L_0)$ from below, $U_r$ also has a unique minimizer. Both minimizers are fixed by $\Aut(L_0)$. If this group acts irreducibly on $\R^n$, both equal $L_0$ in these ranges.
\end{theorem}
\begin{proof}[Proof for moments]
\emph{A fixed domain of integration.} Triangulate $P_Q$ by flags of faces using their vertex averages and zero. Each piece is the image of the fixed simplex $t_i\ge0$, $\sum t_i\le1$ under $y=Y(Q)t$, with $Y$ invertible and linear in $Q$. Put $J=|\det Y|/\det Q$, $F=y^TQ^{-1}y$, $G=F(\det Q)^{-1/n}$ and $q=p/2$. The integrand is $JG^q$.

\emph{Strict convexity.} For fixed simplex coordinates, the determinant normalization contributes the positive curvature needed to control the Jacobian. Indeed, the formula
\[
 y^TQ^{-1}y=\sup_z(2z^Ty-z^TQz)
\]
gives joint convexity in $Q,y$, so $F$ is convex for fixed $t$. Differentiate at $I$ along a traceless symmetric matrix $K$ of Frobenius norm one. The first two derivatives of $(\det Q)^{-1/n}$ are $0$ and $\tr(K^2)/n=1/n$, so $G''\ge G/n$.

Homogeneity in $t$, compactness on $|t|=1$ and finiteness of the flags give $G''/G\ge 1/(2n)$ on a fixed neighborhood for $t\ne0$. There $|J'/J|,|J''/J|\le C$. Completing the square with $u=G'/G$ and $q\ge2$ gives
\[
 \frac{(JG^q)''}{JG^q}
 =\frac{J''}J+2q\frac{J'}J u+q(q-1)u^2+q\frac{G''}G
 \ \ge\ -C-2C^2+\frac{q}{2n}.
\]
For large $p$ the integrated Hessian is positive definite on a fixed ball containing all minimizers by Lemma~\ref{lem:compact}. Hence the minimizer is unique.

\emph{Dependence on the exponent and symmetries.} Factor out $|t|^p$. On compact real subcharts $G/|t|^2$ stays uniformly positive and admits a common local complex logarithm. The analytic implicit function theorem applies at the minimum. By uniqueness every covering symmetry fixes the minimizer. An invariant symmetric matrix has invariant eigenspaces, so irreducibility makes it scalar.
\end{proof}

\begin{proof}[Proof for the uncovered volume]
We prove convexity before determinant normalization and then use strict concavity of the log determinant for uniqueness. For positive forms $Q$ near $I$ define
\[
 B(Q,r)=\vol\{y\in P_Q:y^TQ^{-1}y>r^2\}.
\]
Set $R_0=R(L_0)$. Strict convexity of the squared norm confines its maxima on a polytope to vertices. Thus for $Q$ near $I$ and $r$ near $R_0$, only neighborhoods of vertices $b(Q)$ with $|b(I)|=R_0$ can contribute to $B$.

At each such $b(Q)$ the tangent cone has fixed directions. Every inward unit direction $d$ satisfies $b(I)\cdot d<0$, since otherwise a short segment would leave the ball of radius $R_0$. The bound is uniformly strict by compactness. Choose a common length $\eta>0$ so that the sectors are disjoint, meet no inactive constraints and have strictly decreasing squared norm up to $\eta$. Shrinking the parameter neighborhood keeps the outer ends and the rest of the cell strictly below $r^2$.
For fixed $d$, the length $s(Q)$ outside the ball is the least $t\in[0,\eta]$ with
\[
 (b(Q)+td)^TQ^{-1}(b(Q)+td)\le r^2 .
\]
The squared norm decreases along each ray. Thus the inequality describes the epigraph of $s$ truncated at $\eta$. Joint convexity in $Q,t$ makes the epigraph convex, hence also $s$. Integrating $s(Q)^n/n$ over directions and summing over vertices proves convexity of $B$.

\emph{Uniqueness after normalization.} Suppose two different determinant-one forms in the chart attain the minimum. Their midpoint $Q$ has determinant greater than one by strict concavity of $\log\det$. Moreover
\[
 U_r(L_Q)=B(Q,r(\det Q)^{1/(2n)})/\det Q\le B(Q,r)/\det Q.
\]
Since $r<R_0$, the common minimum is positive. Convexity bounds $B(Q,r)$ by this minimum, so division by $\det Q>1$ gives a strictly smaller value, a contradiction. Lemma~\ref{lem:compact} gives existence and localization. The symmetry argument is the same as for moments.
\end{proof}

\section{The permutohedral domain}\label{sec:permut}
Put $m=n+1$ and $W=\mathbf1^\perp\subset\R^m$. We represent $A_n^*$ by $\Lambda=\pi_W\Z^m$, of covolume $m^{-1/2}$, and use uniform probability on its cell. Scaling all competitors by the same factor preserves the comparisons.

The projected coordinate vectors $b_i=\pi_W e_i$ sum to zero, and any $n$ form a basis. Extend $Q$ from $W$ by zero on $\mathbf1$ and put $c_{ij}=-Q_{ij}$ for $i\ne j$. All traces, determinants and inverses are taken on $W$. The superbase is obtuse precisely when $c_{ij}\ge0$. This representation covers every lattice of Voronoi's first kind. Map the $b_i$ to a chosen obtuse superbase and pull back the metric.

\subsection{The cell and its flags}
In the notation of \eqref{eq:dual} the cell is
\begin{equation}\label{eq:zonotope}
 P_Q=\sum_{i<j}[-c_{ij}/2,c_{ij}/2](e_i-e_j).
\end{equation}
Every point of this sum satisfies the lattice inequalities by $|k|\le k^2$ for integer differences and $u^TQu=\sum_{i<j}c_{ij}(u_i-u_j)^2$. Conversely, sort the coordinates of a linear objective $u$ in decreasing order. Modulo constants, $u$ is a nonnegative combination of indicators of initial segments. Choosing the positive endpoint on each edge oriented in this order attains equality in all the corresponding lattice inequalities at once. Thus the two support functions agree. For an order $\sigma$ the maximizing vertex is
\[
 v_\sigma(Q)=\tfrac12\sum_{a<b} c_{\sigma(a)\sigma(b)}
       (e_{\sigma(a)}-e_{\sigma(b)}).
\]
For positive weights, ordered blocks of equal objective coordinates index the faces. Equality in a lattice inequality at a vertex requires every integer difference in sorted order to be zero or one. The active nonzero vectors are therefore the projected indicators of proper nonempty initial segments, so $I$ is generic.

Permutations act irreducibly on $W$. In any nonzero invariant subspace take a nonzero vector and transpose two unequal coordinates. Subtraction gives a nonzero multiple of a coordinate difference. Its permutations span $W$.

A maximal flag starts at an ordering and merges two adjacent blocks $A,B$ at each step. Its successive face averages differ, up to sign, by
$\frac12\sum_{i\in A,j\in B}c_{ij}(e_i-e_j)$, since internal edges average to zero. Replacing the columns of the flag simplex based at zero by these successive differences preserves the absolute determinant.

Use the orthogonal basis of contrasts $\mathbf1_A/|A|-\mathbf1_B/|B|$ in merge order. Each difference lies in the span of the contrasts up to its own step, with coefficient $\frac12\sum_{i\in A,j\in B}c_{ij}$ on the current contrast. The matrix is therefore triangular, and the ratio of simplex determinants at $Q$ and $I$ is
\[
 T=\prod_{\text{merges }l}(1+\xi_l),\qquad
 1+\xi_l=\frac{m}{|A||B|}\sum_{i\in A,j\in B}c_{ij}.
\]

\subsection{A comparison of covering radii}
Write $R_*$ for the covering radius at $I$ and use the same scale for all competitors. A vertex at $I$ has coordinates $(m+1-2i)/(2m)$ in decreasing order, $1\le i\le m$, so $R_*^2=(m^2-1)/(12m)$ before rescaling. For nonnegative weights, the squared radius before determinant normalization is the maximum of the convex functions $v_\sigma(Q)^TQ^{-1}v_\sigma(Q)$. Permutations preserve this maximum. At trace $n$, the permuted forms average to the identity on $W$. Convexity and determinant normalization therefore give
\begin{equation}\label{eq:radius-average}
             \log(R(L_Q)/R_*)\ge-\frac{\log\det Q}{2n}.
\end{equation}
In particular, $A_n^*$ is the unique optimal covering among lattices of the first kind, by the equality case of the arithmetic-geometric mean inequality. In dimensions four and five its global covering optimality and uniqueness follow from \cite{Val,SV}. Since it is generic and its symmetry group acts irreducibly, Theorem~\ref{thm:generic} proves the uncovered-volume assertion of Theorem~\ref{thm:main}.

\section{Explicit bounds on the exponent}\label{sec:comparison}

To prove the first-kind bound in Theorem~\ref{thm:main}, we average a form over labelings of a Voronoi flag to obtain $I$. The difficulty is that flag simplices have unequal volumes and may collapse at zero weights. Smoothing the metric on a fixed torus controls this loss.

In dimensions four and five we split the comparison by covering density. Near the optimum we prove that all weights are positive and sharpen the flag estimates. At larger densities we bound the uncovered volume near a deepest hole from below.
We use probability moments and natural logarithms.

\subsection{Comparison after smoothing the edge weights}

Use $m=n+1$, $W$, $\Lambda$ and the forms $Q$ of Section~\ref{sec:permut}.
Normalize $\operatorname{tr}_W Q=n$ and let $I$ be the identity on $W$.
Eigenvalues and determinants are taken on $W$. For $q=p/2>1$, define
\[
 J_q(Q)=\mathbb E_x\!\left[\left(\min_{z\in\Lambda}(x-z)^TQ(x-z)\right)^q\right],
 \qquad M(Q)=(\det Q)^{-q/n}J_q(Q),
\]
where $x$ is uniform on $W/\Lambda$. The determinant factor in $M(Q)$
restores the covolume of $\Lambda$.
Write $H=Q-I$, $a=\|H\|_{\rm F}$, $\lambda=\lambda_{\min}(Q)$ and
$D=-\log\det Q$. To smooth the metric, put $P=(1-\epsilon)Q+\epsilon I$
with $0\le\epsilon<1$, allowing $\epsilon=0$ only for positive edge weights.
The bound $P\preceq(1+\epsilon(\lambda^{-1}-1))Q$ compares distances
pointwise on the fixed torus and gives
\begin{equation}\label{eq:transfer-cover}
 \log\frac{M(Q)}{M(I)}
 \ge \frac{qD}{n}-q\epsilon(\lambda^{-1}-1)
        +\log\frac{J_q(P)}{J_q(I)} .
\end{equation}

To bound the last term, average a fixed flag of the ordinary permutohedron uniformly over its labelings. Each merge of blocks $A,B$ contributes a factor
\[
 U_\ell=1+(1-\epsilon)\xi_\ell,\qquad
 \xi_\ell=-\frac{m}{|A||B|}\sum_{i\in A,j\in B}H_{ij},
 \qquad T=\prod_{\ell=1}^n U_\ell .
\]
Thus $T$ is the ratio of flag simplex determinants for $P$ and $I$ in the coordinates of \eqref{eq:dual}. At fixed simplex coordinates put $F=y^TP^{-1}y$, where $y$ combines the flag centers for $P$.
Undoing the permutation makes $y$ linear in the conjugated form. The mean form commutes with all permutations and has trace $n$, so it equals $I$ on $W$. Joint convexity gives $\mathbb E F\ge F_I$, with $F_I$ evaluated at the same simplex coordinates for $I$. To include the volume factor, apply H\"older's inequality to $F=(T^{1/q}F)T^{-1/q}$, obtaining
$\mathbb E(TF^q)\ge F_I^q/(\mathbb E T^{-1/(q-1)})^{q-1}$.
Integrating and using the Jacobian $1/\det P\ge1$, we obtain
\[
 \log\frac{J_q(P)}{J_q(I)}\ge -B,\qquad
 B=\max_{\rm flags}(q-1)\log\mathbb E T^{-1/(q-1)} .
\]
The merge factors may be dependent. With $h=n/(q-1)$, H\"older gives
\begin{equation}\label{eq:flag-cost}
 B\le\max_{\rm flags}\frac1h\sum_{\ell=1}^n\log\mathbb E U_\ell^{-h}.
\end{equation}
In particular $B\le n\log(1/b)$ whenever all $U_\ell\ge b>0$.
When $U_\ell$ is close to one, centering removes the linear error.
Since the row sums and trace of $H$ vanish, $\mathbb E\xi_\ell=0$.
For $0<b<1$ with $U_\ell\ge b$, Taylor's formula yields
\begin{equation}\label{eq:flag-variance}
 B\le \frac{(1-\epsilon)^2}{(1-b)^2}
 \left(\frac{b^{-h}-1}{h}-(1-b)\right)
       \max_{\rm flags}\sum_\ell\mathbb E\xi_\ell^2 .
\end{equation}
Expand $u^{-h}$ to first order at $1$. The remainder divided by $(u-1)^2$ decreases with $u$ by the integral formula. Bound this quotient at $b$, average to cancel the linear term and use $\log x\le x-1$.
For a uniformly random ordered pair of distinct labels $i,j$,
$m^2\mathbb E H_{ij}^2\le ma^2/n$. Jensen's inequality on each merge gives
$\mathbb E\xi_\ell^2\le m a^2/n$, so the sum is at most $m a^2$.

\subsection{First-kind lattices in every dimension}

Suppose $q\ge36nm\log m$ and $a>0$. In \eqref{eq:transfer-cover} the determinant gain must exceed the smoothing cost plus $B$. The eigenvalues $x_i$ of $H$ sum to zero. Since
$x_i-\log(1+x_i)=x_i^2\int_0^1 t/(1+t x_i)\,dt\ge0$, we have
\[
 D\ge\frac{a^2}{2(1+a)},\qquad -\log\lambda\le D+1 .
\]
If $a<1/m$, use $\epsilon=0$ and $b=1/4$ in
\eqref{eq:flag-variance}, since $m|H_{ij}|\le ma/\sqrt2$ for $i\ne j$.
Otherwise take $\epsilon=b=\lambda/m^4$. The original weights are
nonnegative, so every $U_\ell\ge b$. The smoothing cost as a fraction
of the determinant gain satisfies
\[
 \frac{n\epsilon(\lambda^{-1}-1)}{D}
 =\frac{n(1-\lambda)}{m^4 D}
 \le\frac{2n(1+a)}{m^4 a}
 \le\frac{2(m^2-1)}{m^4}\le\frac{16}{81}<\frac15 .
\]
Thus it suffices in both cases to prove $B<4qD/(5n)$.

Let $L_b=\log(1/b)\le D+1+4\log m$. For $D>1/4$ the crude bound suffices. We have
$L_b\le21D\log m$ since $m\ge3$. Thus $B\le nL_b<4qD/(5n)$.
For $D\le1/4$ use the variance estimate. The determinant bound gives $a\le1$ and $a^2\le4D$.
Now $L_b\le(21/4)\log m$ and $h\le 1/(35m\log m)$, so $hL_b\le1/20$.
Using $(b^{-h}-1)/h\le L_b e^{hL_b}$ in \eqref{eq:flag-variance}
and $e^{1/20}\le20/19$, we obtain
\[
 B\le m a^2\frac{20}{19}
 \begin{cases}
    (16/9)\log4 & (a<1/m),\\
    (21/4)\log m & (a\ge1/m)
 \end{cases}
 \ < 23mD\log m<4qD/(5n).
\]
In both ranges \eqref{eq:transfer-cover} gives $M(Q)>M(I)$, proving
the first-kind assertion for every real $p\ge72n(n+1)\log(n+1)$.

\subsection{Covering density in dimensions four and five}

For $n=4,5$ we use the gap between the two best local covering densities. The scripts \texttt{covering\_bounds.py} and \texttt{check\_comparison.py} verify the bounds by rational arithmetic.

Write $R$ for the covering radius, $V$ for covolume and $\Theta=\kappa_n R^n/V$
for covering density, with $\kappa_n$ the unit ball volume. A star
denotes $A_n^*$ at the same covolume. We use the following constants.
\[
\begin{array}{c|rrrrrrr}
 n&p_0&\rho& U& v&\theta&g&C\\ \hline
 4&280&1.0669&1.095&2.55&1.765&2.8&480\\
 5&740&1.0497&1.070&2.30&2.124&3.1&8736
\end{array}
\]
Put $\tau=\Theta/\Theta_*=(R/R_*)^n$. For $\tau\ge\rho$ we will compare radial tails. We first show that every lattice with $\tau<\rho$ admits strictly positive first-kind weights satisfying
\begin{equation}\label{eq:small-D}
                 D\le 2\log\tau<0.132 .
\end{equation}
The determinant bound for such weights follows from \eqref{eq:radius-average},
since $\rho<e^{0.066}$.

Let $\mathcal C$ be the closed set of shapes admitting no strictly positive first-kind weights. We bound $\tau$ first on the boundary of $\mathcal C$, then at interior minima.

Approach any boundary point from the complement by forms of trace $n$. Bounded radii and \eqref{eq:radius-average} give a positive definite subsequential limit. Its weights are nonnegative, with some edge missing since strictly positive weights would put the point in the complement.

Average this form over permutations preserving a missing edge $\{0,1\}$. By \eqref{eq:zonotope} and Section~\ref{sec:permut}, the unnormalized squared radius is the maximum over orders $\sigma$ of convex functions $v_\sigma(Q)^TQ^{-1}v_\sigma(Q)$ with $v_\sigma$ linear. Averaging cannot increase this maximum or, by log concavity, decrease the determinant. Thus the covering density cannot increase.
The averaged form has equal cross weights $t$ between
$\{0,1\}$ and the $r=m-2$ other vertices, and equal weights $w$
among the latter. Rescale to $2t+rw=1$, which leaves the normalized
radius unchanged. The eigenvalues on $W$ are $rt,mt$ and $1$ with
multiplicity $r-1$ for the last group. The vertex with order
$0,1,\ldots,m-1$ has its first two coordinates $rt/2$ and the rest
$-t+(r+1-2i)w/2$ for $1\le i\le r$. Thus its squared norm in
the inverse metric is
\[
 F(t)=\frac{rt}{2}+\frac{r^2-1}{12r}(1-2t)^2.
\]
Its tangent $a_0+b_0t$ at $1/m$ has coefficients
$(14/75,29/30)$ and $(5/18,7/6)$, respectively. Since
$R_*^2=(m^2-1)/(12m)$, weighted arithmetic-geometric means give
\[
 (R/R_*)^{2n}\ge
 \frac{(a_0+b_0t)^n}{rm t^2 R_*^{2n}}
 \ge\frac{(n a_0/(n-2))^{n-2}(n b_0/2)^2}{rm R_*^{2n}}
 =\begin{cases}
  41209/30375 & (n=4),\\
  4000/3087 & (n=5).
 \end{cases}
\]
Both bounds exceed $\rho^2$. Compactness of radius sublevels ensures that $\tau$ attains its minimum on $\mathcal C$. Any interior minimizer is another locally optimal covering. Before scaling, $V_*=1/\sqrt m$ and $R_*^2=(m^2-1)/(12m)$. Hence
$1.765<\Theta_*<1.7656$ for $n=4$ and $2.124<\Theta_*<2.1244$ for $n=5$.
We show that every other locally optimal covering satisfies
\[
 \tau>
 \begin{cases}
  1.88385428/1.7656>1.0669 & (n=4),\\
  2.23011252/2.1244>1.0497 & (n=5).
 \end{cases}
\]
These inequalities exclude an interior minimum below the cutoff
and complete the reduction to \eqref{eq:small-D}. We use $3.14159<\pi<3.14160$ throughout.

\paragraph{Dimension four.}
The classification in \cite[Section 9.4, pp.~100--101]{Val} gives two
other local optima. One has density
$16\kappa_4(1-\alpha)^2/((2-\alpha)^3(1+\alpha))>1.9$, since
$\alpha=(5-\sqrt{13})/2$ lies in $(0.697,0.698)$.
The other has Gram matrix
\[
 Q=\begin{pmatrix}
  3-\gamma&\gamma&-1&-1\\
  \gamma&3-\gamma&-1&-1\\
  -1&-1&2+2\beta&-\beta\\
  -1&-1&-\beta&2+2\beta
 \end{pmatrix},
 \qquad \gamma=\frac{\beta(18\beta^2+39\beta+10)}{(\beta+2)(3\beta+14)} .
\]
Here $\beta$ is the root near $0.544$ of
$81X^5+234X^4-84X^3-601X^2-156X+252$.
This polynomial decreases on $[0.54,0.55]$ and changes sign between
$0.54415$ and $0.54416$. Thus $(\beta,\gamma)$ belongs to
$[0.54,0.55]\times[0.49,0.51]$.

Consider the sphere in the metric $Q$ through
$S=\{0,e_4,-e_1,-e_2,-e_1-e_2-e_3\}$. Its center $c$ satisfies
\[
 y=Qc=\big((\gamma-3)/2,(\gamma-3)/2,1-\beta-\gamma,1+\beta\big)^T .
\]
At each corner of this rectangle, $Q\succ I/2$. Solving the four linear systems gives
\[
 \max_{\rm corners} y^TQ^{-1}y=\frac{2054651}{1460000}<1.408 .
\]
Both bounds hold throughout the rectangle since $Q$ is affine and
$y^TQ^{-1}y$ is jointly convex in $Q,y$. By the triangle inequality,
any integer point on or inside the sphere has Euclidean norm less
than $4$. Direct substitution in the $4(7^4-5)=9584$ nonvertex tests gives
\[
 \min_{\rm corners}\ \min_{k\in\{-3,\ldots,3\}^4\setminus S}
       (k^TQk-2k^Ty)=\frac{49}{50}.
\]
For fixed $k$ the expression is affine in the parameters. The corner bound thus excludes all other sites from the closed ball throughout the rectangle. The script \texttt{covering\_bounds.py} verifies both corner calculations in rational arithmetic.

Write $a=2+3\beta$ and $h=3-2\gamma$, so $\det Q=a^2h$.
At $x=(-4625,-4625,-2875,1498)^T/10000$, completing the square gives
\[
 R^2\ge y^TQ^{-1}y\ge 2x^Ty-x^TQx=u_1a+u_2h+u_3,
\]
where
\[
 (u_1,u_2,u_3)=
 \left(\frac{28913621}{150000000},\frac7{40},\frac{13132499}{37500000}\right).
\]
The arithmetic--geometric mean inequality applied to the four terms
$u_1a/2,u_1a/2,u_2h,u_3$ gives the required strict bound
\[
 \Theta=\frac{\kappa_4R^4}{a\sqrt h}
 \ge 4\pi^2u_1\sqrt{u_2u_3}>1.88385428 .
\]

\paragraph{Dimension five.}
Sch\"urmann and Vallentin \cite[Section 11.1, after Theorem~11.1]{SV}
prove that the Barnes--Trenerry form gives the second-best locally
optimal covering. By \cite[(2.2), (2.4) and (3.1)]{BT}, its parameter,
squared radius and Gram determinant are
\[
 b=\frac{7+3\sqrt{41}}4,\qquad
 R^2=\frac{480+219b+27b^2}{48(5+b)},\qquad
 \det Q=\frac{b(5+b)^4}{4}.
\]
The factor in the determinant comes from the change $x=Ty$ in
\cite[(2.3)--(2.4)]{BT}. The first row of $T$ is $(1,1,0,0,0)$ and
the others are $e_1^T-e_j^T$ for $2\le j\le5$. Thus $|\det T|=2$ and
$T^TQT=(5+b)I-\mathbf1\mathbf1^T$. This last matrix has eigenvalues
$b$ and $5+b$ of multiplicities one and four. The determinant $b(5+b)^4$
printed after (3.1) is therefore $4\det Q$.

Set $l=6.552343$ and $u=6.552344$. The sign change of $6X^2-21X-120$ gives $l<b<u$. Bounding the numerator below and denominators above gives
\[
 \Theta^2=\left(\frac{8\pi^2}{15}\right)^2\frac{R^{10}}{\det Q}
 >\left(\frac{8(3.14159)^2}{15}\right)^2
 \left(\frac{480+219l+27l^2}{48(5+u)}\right)^5
 \frac{4}{u(5+u)^4}
 >(2.23011252)^2 .
\]

\subsection{A local bound on the number of sites}

\begin{lemma}\label{lem:parity-sites}
Suppose $\tau\le U$ and $\operatorname{dist}(z,L)=R$. The closed ball of radius $1.02 R$ centered at $z$ contains at most $2^{n-1}$ lattice sites.
\end{lemma}
\begin{proof}
We count affine bases from below by reduction modulo two and from above by the radius constraint. First we check that the sites are distinct modulo $2L$.

Since $\Theta\le U\Theta_*$, the bounds on $\Theta_*$ give $V>vR^n$ and $\Theta<3$. Let $\ell$ be the shortest nonzero length. Projection orthogonal to a shortest vector gives a covering of radius at most $R$ and covolume $V/\ell$. Hence
$\ell/R\ge\kappa_n/(\Theta\kappa_{n-1})>1/3$.

Two distinct sites congruent modulo $2L$ have a lattice midpoint at distance at least $R$ from $z$. By the parallelogram law half their difference would be a nonzero lattice vector of norm at most $R\sqrt{1.02^2-1}<R/3$.

If the bound fails, choose $N=2^{n-1}+1$ sites in the ball. Their $N$ distinct reductions span $\mathbb F_2^n$ affinely. Let $r$ be the largest number in an affine hyperplane. Then $n\le r\le N-1$. Put
\[
                     P(k,d)=k\prod_{i=0}^{d-1}(k-2^i)_+.
\]
The number $A$ of unordered affine bases among the $N$ points satisfies
\[
 A\ \ge\ \max\left\{\frac{P(N,n-1)(N-r)}{(n+1)!},
                        \frac{P(r,n-1)(N-r)}{n!}\right\}.
\]
For the first bound, choose $n$ affinely independent points successively,
avoiding spans of sizes $2^i$ for $0\le i\le n-2$, then one outside
their hyperplane. For the second, start in a fixed maximizing hyperplane.
Only the point outside this hyperplane is distinguished. For $r\le 2^{n-2}$ use only
the first bound. Minimizing over integer $r$ gives $52.5$ and $2652$,
respectively.

For the upper bound, put $y_i=(z_i-z)/R$ for the selected sites
$z_i$ and form the matrix $Y$ with columns $(1,y_i^T)^T$. Each affine
basis modulo two gives a maximal minor of absolute value at least
$V/R^n$, since the determinant in lattice coordinates is odd.
Cauchy--Binet, a Schur complement and the arithmetic--geometric mean
inequality give
\[
 A v^2 \le \det(YY^T)
 =N\det\left(\sum_i(y_i-\bar y)(y_i-\bar y)^T\right)
 \le N\left(\frac{N(1.02)^2}{n}\right)^n .
\]
This implies $A<42$ or $A<1780$, respectively, contradicting the lower bounds.
\end{proof}

\subsection{A lower bound near the covering radius}

Suppose $\rho\le\tau\le U$. Near a deepest hole $z$ as in Lemma~\ref{lem:parity-sites}, we bound the uncovered volume from below. Let $\ell$ be the shortest nonzero lattice length and fix $0<s\le1/25$. The ball of radius $1.5sR$ about $z$ embeds in the torus since $3sR<\ell$.

Consider points at distance $csR$ from $z$, with $1\le c\le1.5$. Only sites counted in the lemma can cover them at radius $(1-s)R$, since $1-s+1.5s\le1.02$. For a covering site at distance $dR$ from $z$, the angle at $z$ between the site and the point has cosine at least
\[
      \frac{d^2+c^2s^2-(1-s)^2}{2dcs}\ \ge\ 1/c.
\]
Indeed this expression is increasing for $d\ge1$, and at $d=1$ it is $1/c+s(c^2-1)/(2c)$. For a uniform direction the probability of cosine at least $u\in[0,1]$ is bounded by
\[
 C_4(u)=0.601(1-u)^{3/2},\qquad C_5(u)=\tfrac34(1-u)^2 .
\]
These bounds follow by integrating the densities $2\sqrt{1-u^2}/\pi$ and $3(1-u^2)/4$ with $1-u^2\le2(1-u)$.

For $c<1$ all directions remain uncovered. Put $c_j=1+j/100$. Integrating the union bound over spherical shells, using each outer endpoint, gives
\[
 \Pr\{\operatorname{dist}(Y,L)>(1-s)R\}
 \ge \Theta s^n\left[1+\sum_{j=1}^{50}(c_j^n-c_{j-1}^n)
                 \big(1-2^{n-1} C_n(1/c_j)\big)_+\right]
 \ge g\Theta s^n ,
\]
where $Y$ is uniform on the torus. The bracket exceeds $2.86$ and
$3.14$, respectively. Integrate against $p(1-s)^{p-1}$ on $0<s<1/25$.
At $p=p_0$ the retained fraction of the beta integral is
\[
 1-\sum_{i=0}^n\binom{p_0+n}{i}(1/25)^i(24/25)^{p_0+n-i}>0.989 .
\]
The fraction increases with real $p$ since the ratio of normalized densities at larger and smaller $p$ decreases in $s$. Thus
\[
 \binom{p+n}{n}\frac{\mu_p(L)}{R_*^p}>
  0.989\,g\theta\,\rho^{1+p/n}\qquad(p\ge p_0).
\]
For $\tau>U$, the lower bound $\mu_p(L)\ge R^p/\binom{p+n}{n}$ of Lemma~\ref{lem:compact}, rescaled to covolume $V$, gives $U^{p/n}$ as a strict lower bound on the same expression.

\subsection{Computing the reference moments by a face recurrence}

A face recurrence gives the exact reference moment of $A_n^*$ at $p_0$. Comparing growth rates then extends the bound to all real $p\ge p_0$.

Return to the unscaled lattice $\Lambda$. For each face $F$ of its
Voronoi cell, let $E_j(F)$ be the average of $(\|x\|^2/R_*^2)^j$ on $F$.
Let $h(F)$ be the squared distance from zero to its affine hull divided
by $R_*^2$. Write $m=n+1$. An ordered partition with block sizes
$s_1,\ldots,s_k$ specifies a face of dimension $d=m-k$. After centering,
the face is an orthogonal product of ordinary permutohedra of those
sizes with coordinate increments $1/m$. Thus
\[
               h(F)=1-\frac{\sum_i s_i(s_i^2-1)}{m(m^2-1)}.
\]
Each block of size $s$ contributes intrinsic volume
$\sqrt{s}\,w(s)/m^{s-1}$, where $w(s)=s^{s-2}$ and $w(1)=1$. This follows by scaling the cell of $\pi_{\mathbf1^\perp}\mathbb Z^s$ by $s/m$. A split of this block into consecutive subblocks of sizes $a,b$ has distance $\sqrt{sab}/(2m)$ from the center in the affine hull of $F$, by taking the two coordinate averages. Multiplying this distance by the ratio of the new face volume to the old gives
\[
                         \frac{ab\,w(a)w(b)}{2w(s)} .
\]
Apply the divergence theorem in $F$ to the position vector relative to its center multiplied by $(\|x\|^2/R_*^2)^j$. The resulting recurrence is
\[
 (2j+d)E_j(F)=2j h(F)E_{j-1}(F)
    +\sum_{\text{blocks }s}\sum_{a=1}^{s-1}\binom{s}{a}
           \frac{ab\,w(a)w(b)}{2w(s)} E_j(F_{a,b}),\qquad b=s-a .
\]
Here $F_{a,b}$ denotes the split face. Only block sizes matter by symmetry. Set $E_0=1$ on every face and $E_j=1$ at vertices. Proceed by increasing $j$, then by dimension at fixed $j$. For real $p\ge p_0$ write
\[
 A(p)=\binom{p+n}{n}\frac{\mu_p(L_*)}{R_*^p},\qquad
 B(p)=\min\{U^{p/n},\ 0.989\,g\theta\,\rho^{1+p/n}\}.
\]
For $\tau\ge\rho$, the corresponding quantity for a competitor
strictly exceeds $B(p)$. Taking $F$ to be the whole reference cell gives
$A_*=A(p_0)=\binom{p_0+n}{n}E_{p_0/2}(F)$. Set $B_*=B(p_0)$.
The recurrence and tail bounds give the following rational comparisons,
verified in \texttt{check\_comparison.py}.
\[
 \begin{aligned}
 n=4,\quad p_0=280 &\qquad A_*<479.865<480<485.157<B_*,\\
 n=5,\quad p_0=740 &\qquad A_*<8735.756<8736<8962.452<B_*.
 \end{aligned}
\]
It suffices to verify $A_*<C<B_*$ at $p_0$. Indeed, $U>\rho>1$, so each term defining the minimum $B(p)$ grows by a factor of at least $\rho^{(p-p_0)/n}$ from $p_0$ to $p$. For the reference term,
$\mu_p(L_*)/R_*^p$ is nonincreasing, and
\[
 \frac{d}{dp}\log\binom{p+n}{n}
 =\sum_{j=1}^n\frac1{p+j}<\frac n{p_0}<\frac{\log\rho}{n},
\]
where the last inequality follows from $\log\rho\ge1-1/\rho$. Integrating gives
\[
 \frac{A(p)}{B(p)}
 \le \frac{A_*}{B_*}
 \exp\!\left[\left(\frac n{p_0}-\frac{\log\rho}{n}\right)(p-p_0)\right]<1 .
\]
Thus for $\tau\ge\rho$ the competitor's moment strictly exceeds the reference moment for all real $p\ge p_0$.

\subsection{The remaining first-kind forms}

Now suppose $\tau<\rho$ and use the representation in \eqref{eq:small-D}
with $a>0$. We sharpen the determinant bound using the third moment
of the eigenvalues. For a traceless symmetric matrix $H$ of Frobenius
norm $a$,
\[
 \operatorname{tr}(H^3)\le c_n a^3,\qquad
 c_n=\frac{n-2}{\sqrt{n(n-1)}}.
\]
Indeed, at a constrained maximum the eigenvalues satisfy a common
quadratic equation by the Lagrange multiplier rule. Since $a>0$ and
the trace vanishes, exactly two distinct values occur. With $k$ positive
eigenvalues the ratio is $(n-2k)/\sqrt{nk(n-k)}$, largest at $k=1$.
Writing $x_i$ for the eigenvalues of $H$, Jensen's inequality for
$1/(1+t x_i)$ with weights $x_i^2/a^2$ and density $2t$ on $[0,1]$
gives
\[
 D=\sum_i x_i^2\int_0^1\frac{t\,dt}{1+t x_i}
 \ge\frac{a^2}{2+(4/3)c_n a}.
\]
The same inequality holds with any $c\ge0$ satisfying
$\operatorname{tr}(H^3)\le c a^3$ in place of $c_n$, since the
weighted mean of $t x_i$ is then at most $2ca/3$.
In particular $a<0.6$ using $c=0.578,0.671$, respectively. Put $r=(1-\lambda_{\min}(Q))/a$. The trace constraint gives $r\le\sqrt{(n-1)/n}$ by Cauchy--Schwarz on the other $n-1$ eigenvalues. We use the following upper bounds $(\beta,c)$ for $r$ and $\operatorname{tr}(H^3)/a^3$.
\[
\begin{array}{c|cc}
 &\beta&c\\\hline
 n=4,\ r\le0.68&0.68&0.578\\
 n=4,\ r>0.68&0.867&0.09\\
 n=5&0.895&0.671
\end{array}
\]
The second row uses $\operatorname{tr}(H^3)/a^3\le(1-r^2)^{3/2}-r^3$ by isolating the smallest eigenvalue.

Recall $q=p/2$ and $h=n/(q-1)$. For a merge of blocks of sizes $i,j$,
write $\xi$ for its random variable $\xi_\ell$ and $U_\xi=1+(1-\epsilon)\xi$.
Since $\lambda=1-ra$, equations \eqref{eq:transfer-cover} and
\eqref{eq:flag-cost} give
\[
 \log\frac{\mu_p(L)}{\mu_p(L_*)}
 \ge \frac{qD}{n}-q\epsilon\frac{ra}{1-ra}
       -\max_{\rm flags}\sum_{\rm merges}\frac1h\log\mathbb E U_\xi^{-h}.
\]
Small perturbations require no smoothing. If $a\le1/n$, take $\epsilon=0$. Then $U_\xi\ge1-ma/\sqrt2>0.1$. Equation \eqref{eq:flag-variance} gives a penalty at most $2\sum\mathbb E\xi^2\le 2m a^2$, since
\[
                \frac{(10^h-1)/h-0.9}{0.9^2}<2 .
\]
This is strictly smaller than $qD/n$ for $q\ge p_0/2$.

For $a>1/n$ take $\epsilon=1/128,1/256$, respectively. The weights satisfy $U_\xi\ge\epsilon$. To sharpen the bound we distinguish the two signs of the perturbation. Expand $U_\xi^{-h}$ to first order about $1$ and divide the remainder by $h\xi^2$. For negative $\xi$ the quotient is bounded by
\[
       (\epsilon^{-h}-1)/h-(1-\epsilon)
        \le R_0,\qquad R_0=4.215,\ 4.770,
\]
and on positive $\xi$ by $R_+=(1+h_0)/2$, where $h_0=n/(p_0/2-1)$. Both estimates follow from monotonicity of the integral remainder and evaluation at $h=h_0$. The random variable $\xi$ has mean zero and is uniform on a list of length
\[
                  N_{ij}=\binom mi\binom{m-i}{j}/(1+\mathbf1_{i=j}).
\]
The positive entries account for at least a fraction $1/N_{ij}$ of
the second moment. Indeed, for a nonzero list the square of their sum
is at least the sum of squares of negative entries and at most
$N_{ij}-1$ times the sum of positive squares. Thus
\[
     h^{-1}\log\mathbb E U_\xi^{-h}
       \le \big(R_0-(R_0-R_+)/N_{ij}\big)\mathbb E\xi^2 .
\]

For $t=\sum H_{ii}^2/a^2$ the variance ratio is
\[
 V_{ij}(t)=\frac{\mathbb E\xi^2}{a^2}
  =\frac{m}{nij}\left(1-t+\frac{(i+j-2)(2t-1)}{m-2}
                  +\frac{(i-1)(j-1)(2-6t)}{(m-2)(m-3)}\right).
\]
To derive this formula, fix the first edge in the expansion of the
squared block sum. The second edge is either the same edge, an incident
edge or a disjoint edge. The zero row sums and trace give the respective
product sums $a^2(1-t)$, $a^2(2t-1)$ and $a^2(2-6t)$ over ordered
distinct labels. The three cases have $1,i+j-2,(i-1)(j-1)$ choices,
respectively.

Each flag defines a binary tree of merges. The weighted sum of variance bounds is affine in $t\in[0,1]$, so it suffices to maximize over trees at the two endpoints. For a fixed final split, the two subtrees can be optimized independently. Starting with $B_1(t)=0$, we obtain
\[
 B_s(t)=\max_{\substack{i+j=s\\i,j>0}}\left(
 B_i(t)+B_j(t)+\big(R_0-(R_0-R_+)/N_{ij}\big)V_{ij}(t)\right).
\]
Thus $\max_{t=0,1}B_m(t)$ is below $11.9$ in dimension four and $18$ in dimension five. These bounds hold even for unattainable endpoints.

Split $[1/n,0.6]$ at $0.3,0.4,0.5$ in dimension four and use the whole
interval in dimension five. On each subinterval $[l,u]$ the determinant
gain minus the smoothing cost, divided by $a^2$, is at least
\[
 q\left(\frac1{n(2+(4/3)c u)}
       -\frac{\epsilon\beta}{\min\{l(1-\beta l),u(1-\beta u)\}}\right).
\]
For each row of the table this bound exceeds $11.9$ in dimension four or
$18$ in dimension five already at $q=p_0/2$. The comparison thus remains strict
for all $q\ge p_0/2$.
Together with the uncovered-volume argument of Section~\ref{sec:permut},
this proves Theorem~\ref{thm:main}.

\section{First variation of the distance moment}\label{sec:variation}
The first variation along $L_t=\exp(tH/2)L$, for $H$ real symmetric and traceless, is
\begin{equation}\label{eq:firstvar}
 \left.\frac{\dd}{\dd t}\mu_p(L_t)\right|_{t=0}=
 \frac{p}{2\,\vol V(L)}\int_{V(L)}\|x\|^{p-2}x^THx\,\dd x .
\end{equation}
Pull the integral back to the fixed cell $V(L)$. The integrand is the minimum of $\|\exp(tH/2)(x-v)\|^p$ over $v\in L$. Only finitely many sites matter locally. At $t=0$ almost every $x$ has the unique nearest site $v=0$. The factors $\exp(\pm |t|\|H\|_{\mathrm{op}}/2)$ bound the change in norms, giving an integrable bound on the difference quotients even for $0<p<1$. These variations suffice since the skew part of a deformation generates an infinitesimal rotation and the trace controls volume.
\section{Finite tests for stationarity}\label{sec:face-compression}

For a fixed volume-preserving deformation the first variation is proportional to a moment of a single signed measure. We count face classes, then use one differential equation per class to bound the number of vanishing moments.

\subsection{Counting faces up to translation and inversion}

For $n\ge2$, define the following quantities using Stirling numbers of the second kind.
\[
       F_n=\sum_{j=0}^n j!\left\{\begin{matrix}n\\j\end{matrix}\right\},
       \qquad t_n=F_n+2^{n-1}-1 .
\]
Thus $F_n$ is the number of ordered partitions of an $n$-element set.

\begin{theorem}\label{th:exactfaces}
An $n$-dimensional lattice Voronoi tiling has at most $t_n$ nonempty proper faces modulo lattice translations and inversion. Modulo translations alone, the number of faces of codimension $j$ is at most $j!\left\{\begin{smallmatrix}n+1\\j+1\end{smallmatrix}\right\}$. The lattice $A_n^*$ attains all these bounds.
\end{theorem}

\begin{proof}
Let $D_x$ be the convex hull of the sites of $L$ nearest to $x$. We first verify that these polytopes form a periodic subdivision dual to the Voronoi tiling, with $j$-faces corresponding to faces of codimension $j$. The affine function
\[
     \ell_x(y)=2x\cdot y-\|x\|^2+\operatorname{dist}(x,L)^2
\]
lies below the squared norm on lattice sites, with equality precisely at the nearest sites. Thus any nonempty $D_x\cap D_z$ is the face cut out on both polytopes by $\ell_x=\ell_z$. Moving $x$ slightly in an exposing direction realizes the corresponding face of $D_x$.

For coverage, fix $y$ and maximize $\ell_x(y)$ over $x$. Bounded distance to $L$ implies $\ell_x(y)\to-\infty$ as $\|x\|\to\infty$. At any maximizer, $y\in D_x$. Otherwise separation gives a direction increasing all active terms in
$\ell_x(y)=\min_{w\in L}(\|w\|^2+2x\cdot(y-w))$,
and only finitely many sites matter locally. The nearest sites determine the Voronoi face containing $x$ in its relative interior. Their differences span its normal space, proving the dimension correspondence.

It now suffices to count simplices. Order the sites lexicographically in lattice coordinates. Cone the least vertex of each cell over the recursively triangulated facets that omit it. These triangulations agree on common faces and commute with translations. Each $j$-face contains a $j$-simplex whose relative interior determines that face.

For each integer $m\ge1$, partition the $m^n$ points of $m^{-1}L/L$ by simplex relative interiors. Distinct translates have disjoint relative interiors, so points assigned to a representative $j$-simplex with vertices $v_i$ lift uniquely to its relative interior. Splitting the scaled barycentric coordinates into integer and fractional parts gives
\[
       (w,m)=\sum_{i=0}^j(k_i+\lambda_i)(v_i,1),
       \qquad w\in L,\quad k_i\in\Z_{\ge0},\quad 0<\lambda_i\le1 .
\]
Independence of the vectors $(v_i,1)$ leaves only finitely many fractional vectors with $\sum_i\lambda_i(v_i,1)\in L\times\Z$. For each, $s=\sum_i\lambda_i$ is an integer between $1$ and $j+1$. Counting the integral parts and applying Vandermonde's identity gives
\[
  \binom{m-s+j}j
       =\sum_{i=0}^j\binom{j+1-s}{j-i}\binom{m-1}i .
\]
All coefficients are nonnegative. Taking $\lambda_i=1$ for all $i$ shows that every simplex contributes at least one copy of $\binom{m-1}j$. Comparing coefficients with
\[
      m^n=\sum_{j=0}^n j!\left\{\begin{matrix}n+1\\j+1\end{matrix}\right\}
                           \binom{m-1}j
\]
proves the translation bound. The last formula counts maps from $n$ elements to $m$ labels. Assign label one to an extra element and partition the enlarged domain into nonempty fibers.

For $A_n^*$, up to translation the nearest sites at a Voronoi vertex are zero and the projected proper nonempty initial sums of a permutation of the $n+1$ labels (Section~\ref{sec:permut}). Successive differences form a lattice basis. Thus maximal simplices are unimodular and $\lambda_i=1$ at every vertex is the only fractional choice on any simplex, giving equality.

The translation bounds sum to $2F_n$. Deleting the extra element from the first block of an ordered partition either removes that block or leaves it nonempty. Each ordered partition of the original set thus has two preimages.

Inversion fixes exactly $2^n$ translation classes, including the full cell. A representative $F=z-F$, $z\in L$, has unique center $z/2$ in its relative interior. Conversely, each lift of a torus point of order dividing two lies in a unique relatively open face fixed by reflection in that lift. Changing the lift translates the face. Pairing the remaining classes and excluding the full cell gives the sharp bound $t_n$.
\end{proof}

\subsection{How many orders suffice?}

The first two tests use progressions of step two. The third allows arbitrary positive orders. For $t\ge1$ and $e\in\{0,1\}$ put
\[
\begin{split}
 R_n(j)&=\left\lfloor\frac{\max(0,j+1-n)^2}{4}\right\rfloor
                  \quad(j\in\Z),\\
 K_{n,e}(t)&=\max_{1\le j\le t+e}
      \left((t+e)(j-1)-\binom j2-R_n(j-1-e)\right),\\
 C_n(t)&=\frac{2t(t^2+2)}3-2\sum_{j=1}^tR_n(j)-1 .
\end{split}
\]
The maximum is over integers. For fixed $n$, $K_{n,e}(t)=t^2/3+O_n(t)$ and $C_n(t)=t^3/2+O_n(t^2)$.

\begin{theorem}[Tests for universal stationarity]\label{th:propertests}
Put $t=t_n$. If a lattice is stationary for $M_p$ at every order in one of the following lists, then it is stationary for all $p>0$.
\begin{enumerate}
\item[(i)] The first $K_{n,0}(t)$ positive even orders.
\item[(ii)] The $K_{n,1}(t)+1$ orders $p_0+2j$, $0\le j\le K_{n,1}(t)$, for any $p_0>0$.
\item[(iii)] Any $C_n(t)$ distinct positive orders. Multiplicities are allowed if every first variation and its exponent derivatives through order $k-1$ vanish at each order of multiplicity $k$.
\end{enumerate}
\end{theorem}

\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & $t_n$ & First even & Shifted & Arbitrary\\
\midrule
3 &16&90&107&2\,247\\
4 &82&2\,294&2\,377&283\,967\\
5 &556&103\,598&104\,155&86\,478\,299\\
\bottomrule
\end{tabular}
\end{center}
The last three columns give the test lengths in the order of the theorem. Theorem~\ref{th:order2station} improves all three bounds in dimension three.

\subsection{The first variation as a facet integral}

Let $P=V(L)$ have unit volume. For each face $F$, project zero onto its affine hull to obtain $a_F$ and set $h_F=\|a_F\|^2$. For a facet $F$ with outward unit normal $N_F$, the point $a_F=\sqrt{h_F}N_F$ is its center of symmetry. Indeed, for adjacent site $v$, reflection $x\mapsto v-x$ exchanges the two cells. For symmetric $H$ and $p>0$ the divergence theorem applied to $\|x\|^p Hx$ gives
\begin{equation}\label{eq:facet-flux}
 \int_P\left(\operatorname{tr}(H)\|x\|^p
       +p\|x\|^{p-2}x^THx\right)\dd x
 =\sum_{F\text{ facet}}\sqrt{h_F}\,N_F^THN_F\int_F\|x\|^p\dd x .
\end{equation}
Reflection about $a_F$ preserves the radial weight and reverses $x-a_F$, so the tangential contribution to the flux vanishes. For traceless $H$, the left side equals twice the first variation in \eqref{eq:firstvar}.

Let $\nu_F$ denote the image of intrinsic volume on $F$ under $u=\|x\|^2$, with unit mass at a vertex. For each traceless symmetric $H$ form the signed measure
\[
     \nu=\sum_{F\text{ facet}}\sqrt{h_F}\,N_F^THN_F\,\nu_F .
\]
At $p=0$, \eqref{eq:facet-flux} gives $\nu$ total mass zero. Its support is compact in $(0,\infty)$. By polynomial approximation, universal stationarity is equivalent to $\nu=0$ for every such $H$. We must show that vanishing of $\int u^{p/2}\dd\nu$ on any one list forces $\nu=0$.

For a facet $G$ of a $k$-face $F$, let $\delta_{FG}$ be its signed distance from $a_F$ along the unit outward normal within the affine hull of $F$. The divergence theorem on $F$ for $(x-a_F)\varphi(\|x\|^2)$ with a smooth test function $\varphi$ yields the distributional identity
\[
     2(u-h_F)\nu_F'=(k-2)\nu_F-
                      \sum_{G\text{ facet of }F}\delta_{FG}\nu_G .
\]
The $-2$ comes from the derivative of $u-h_F$ in the pairing. For $k=0$ this is $(u-h)\delta_h'=-\delta_h$.

Faces of $P$ related by translation and inversion give identical equations. Corresponding points have equal norm, their common distance to $L$. The difference of squared norms is affine, so equality extends to the affine hulls. Thus the measures and levels $h_F$ agree. Ordering the classes by decreasing dimension gives at most $t$ equations
\[
                 (u-h_i)\nu_i'=\sum_j c_{ij}\nu_j,\qquad
                 c_{ii}=\alpha_i=(\dim F_i-2)/2 .
\]
Every nonzero off-diagonal term involves a face of strictly lower dimension.

\subsection{Wronskian bounds for the three tests}

\begin{proof}[Proof of Theorem~\ref{th:propertests}]
Fix $H$ and its facet measure $\nu$. The two progressions give consecutive vanishing coefficients of a Cauchy transform at infinity. For arbitrary orders we instead count sign changes of the density. The same Wronskians control both counts.

Take $a=0$ for list (i) and $a=p_0/2$ for list (ii). For $x$ larger than all squared radii in the cell, define the weighted Cauchy transforms
\[
           Y_i(x)=x^{-a}\int\frac{u^a}{x-u}\dd\nu_i(u).
\]
Testing the face equations against $u^a/(x-u)$ gives
\[
         (x-h_i)Y_i'=\sum_jc_{ij}Y_j
                   -ah_i x^{-a-1}\int u^{a-1}\dd\nu_i(u).
\]
Here we used the product rule and
$x u^{a-1}/(x-u)=u^a/(x-u)+u^{a-1}$. All integrals are regular since the supports stay away from zero.

For $a>0$, append $Y_*=x^{-a-1}$ with $xY_*'=(-a-1)Y_*$ to absorb the last term. Put $e=\mathbf1_{\{a>0\}}$. The resulting homogeneous system $Y'=\mathcal B Y$ has $m\le t+e$ rows. Row $i$ is a constant vector divided by $x-h_i$, with $h_*=0$ and $\alpha_*=-a-1$ in the extra row. The diagonal numerators decrease strictly along each nonzero off-diagonal entry.

\paragraph{Clearing denominators.}
At a pole belonging to a single row, a change of basis confines the singularity to one column. This bounds the pole order of every minor.
Let $w$ give the coefficients of $\nu$ in the face measures, with zero for any appended coordinate. Starting from $b_0=w$, define $b_{j+1}=b_j'+b_j\mathcal B$. Then $(wY)^{(j)}=b_jY$. Let $D_k$ have rows $b_0,\ldots,b_{k-1}$. For each $k$-column minor $M$ of $D_k$ we claim
\begin{equation}\label{eq:jetpol}
           P^{k-1}M\in\R[x],\qquad P=\prod_{i=1}^m(x-h_i),
           \qquad \deg(P^{k-1}M)\le m(k-1)-\binom{k}{2}.
\end{equation}
First assume the poles are distinct and no diagonal residue is a positive integer. Near $h_i$ write $z=x-h_i$ and $z\mathcal B=R+\sum_{j\ge1}R_j z^j$. The residue $R$ has rank at most one. For $m-1$ independent choices of $y_0\in\ker R$, solve successively
\[
              (jI-R)y_j=\sum_{s=1}^jR_s y_{j-s}
                    \qquad(1\le j\le k-1).
\]
Triangularity and the residue assumption make these systems invertible. Then $y=\sum_{j<k}y_j z^j$ satisfies $y'-\mathcal By=O(z^{k-1})$. Since $b_j=O(z^{-j})$, induction using
$b_{j+1}y=(b_jy)'+b_j(\mathcal B y-y')$
gives $b_jy=(wy)^{(j)}+O(z^{k-j})$ for $j<k$.

Complete the $m-1$ columns to a matrix invertible near the pole. Right multiplication by this matrix leaves $D_k$ with at most one singular column of pole order at most $k-1$. Expanding minors after multiplication by the regular inverse gives the same bound for $M$. At infinity $b_j=O(x^{-j})$ gives the degree bound.

For repeated poles or exceptional residues, perturb the poles and diagonal numerators. The degree bound is uniform, so interpolation at fixed regular points of the limiting system gives coefficientwise convergence. Evaluating at every other regular point proves \eqref{eq:jetpol} even for repeated factors of $P$.

\paragraph{Leading exponents.}
Choose an upper triangular fundamental matrix $U$ near positive infinity with diagonal $(x-h_i)^{\alpha_i}$. We can take column $i$ to be $x^{\alpha_i}$ times a convergent series in $1/x$. Construct it upwards from the diagonal, setting unreachable entries to zero. Each row $j<i$ reached from $i$ by triangular recursion satisfies $\alpha_j>\alpha_i$. After division by $(x-h_j)^{\alpha_j}$, the required derivative is $x^{\alpha_i-\alpha_j-1}$ times a convergent series in $1/x$. Integration from infinity gives the expansion without logarithms.

Read the entries of $wU$ from left to right, retaining each function outside the real span of its predecessors. Each initial Wronskian $W_k$ of the retained functions is nonzero somewhere. Indeed, reducing their Taylor series at a regular point to distinct leading powers gives a nonzero Vandermonde determinant. If $I$ indexes the first $k$ retained functions, then
\[
      W_k=\det((D_k)_I)\prod_{i\in I}(x-h_i)^{\alpha_i}.
\]
Indeed $D_kU$ contains the derivatives through order $k-1$. In $D_k=(D_kU)U^{-1}$ a skipped column of $D_kU$ is a constant combination of earlier retained columns. Hence the induced change on retained columns is triangular with diagonal $1/U_{ii}$. By \eqref{eq:jetpol},
\[
            |W_k|\gg x^{-m(k-1)+\sum_{i\in I}\alpha_i}
                   \qquad (x\longrightarrow+\infty).
\]

Take $j$ independent ordinary columns of $wU$, excluding the appended coordinate. Column $i$ has exponents in $\alpha_i-\Z_{\ge0}$, so ties require face dimensions of the same parity. For equal leading powers, subtract a multiple of the earlier column from the later one. Repetition separates the leading exponents while preserving each original exponent class modulo one.

The total loss from the original exponents $\alpha_i$ is at least $R_n(j)$. Only $n$ half-integral powers lie in $[-1,(n-3)/2]$. The $s$th largest power below $-1$ is at most $-1-s/2$. Its loss is integral, hence at least $\lceil s/2\rceil$. Summing through $(j-n)_+$ gives $R_n(j)$.

\paragraph{The two progressions.}
Suppose $wY\ne0$ and let $k$ be the number of retained functions. The expansion of $x^{a+1}wY$ in $1/x$ has coefficients $\int u^{a+j}\dd\nu$ for $j\ge0$. Assume the first $K$ vanish. Since $Y$ is a constant combination of columns of $U$, express $wY$ in the retained basis.

In $W_k$, replace a function with nonzero coefficient by $wY$. This multiplies $W_k$ by that coefficient. At least $k-1-e$ of the remaining $k-1$ columns admit the preceding reduction. If $i$ indexes the replaced column, termwise differentiation gives
\[
 |W_k|\ll x^{-a-1-K+\sum_{j\in I\setminus\{i\}}\alpha_j
                            -R_n(k-1-e)-\binom{k}{2}} .
\]
Combining the two bounds and using $\alpha_i\ge-a-1$ gives
\[
       K\le m(k-1)-\binom{k}{2}-R_n(k-1-e)\le K_{n,e}(t).
\]
For $a=0$, the zero total mass and list (i) give one more vanishing coefficient than this bound permits. For $a=p_0/2$, list (ii) does so directly. Hence $wY=0$. Polynomial approximation on the compact support gives $u^a\nu=0$ and thus $\nu=0$.

\paragraph{Arbitrary orders.}
To count sign changes, we need a single polynomial for each initial Wronskian across \emph{all} intervals between levels.
Take $a=e=0$. Between levels the face measures satisfy the same regular system as the transforms. Multiplying by the inverse of a local fundamental matrix gives a distribution with zero derivative, hence a constant. Thus each measure has analytic density on each interval. Since facets have positive dimension, $\nu$ has no atoms at the levels.

For the first $k$ retained columns, reducing all leading powers gives
\[
     \deg\big(P^{k-1}\det((D_k)_I)\big)
                 \le m(k-1)-\binom{k}{2}-R_n(k),
\]
by the Wronskian formula and the loss of $\binom{k}{2}$ from differentiation.

To see why the retained indices work on every interval, consider any initial set of columns of $D_m$. Its rank over $\R(x)$ is unchanged by extension to meromorphic functions. Right multiplication of the full matrix by an invertible upper triangular fundamental matrix also preserves this rank. By the Wronskian criterion, the rank counts independent scalar functions. The diagonal factors never vanish, so the same polynomial bounds the zeros on every interval.

On one interval write $f_1,\ldots,f_r$ for the retained scalar functions and $z(f)$ for the distinct zero count. For any nonzero output $y=\sum_{i=1}^j\lambda_i f_i$ with $\lambda_j\ne0$ we have
\[
       z(y)\le j-1+2\sum_{i=1}^j z(W_i).
\]
For $j=1$ this is immediate. Otherwise apply the Wronskian estimate of Koiran, Portier and Tavenas \cite[Theorem~9 in the arXiv version]{KPT} to
$f_1,\ldots,f_{j-1},y-\sum_{i<j}f_i$. Their sum is $y$ and only the last initial Wronskian changes, by the nonzero factor $\lambda_j$.

Summing over the at most $m+1$ intervals, we bound the total number of strict sign pieces of the density of $\nu$ by
\[
        t(t+1)+2\sum_{k=1}^t
             \left(t(k-1)-\binom{k}{2}-R_n(k)\right)=C_n(t)+1 .
\]
Intervals of zero density contribute nothing. Extending the sum to $t$ adds only nonnegative terms. Ignoring gaps of zeros gives at most $C_n(t)$ sign changes.

\paragraph{From sign changes to moments.}
If $\nu\ne0$ and its density changes sign $s$ times, then $\int u^{p/2}\dd\nu$ has at most $s$ real zeros counted with multiplicity. Otherwise choose $s+1$ corresponding powers $u^{p/2}$ and exponent derivatives, starting at order zero for each repeated exponent. Every nontrivial combination has at most $s$ positive roots counted with multiplicity. Set $u=\exp v$, divide by the first exponential and differentiate, then apply induction and Rolle's theorem.

Choose a point at each of the $s$ sign changes, using the intervening gap if necessary. Vanishing there imposes $s$ homogeneous conditions on $s+1$ coefficients. For a nonzero solution these zeros are simple and exhaust the positive roots. Up to sign the combination has the sign of the density almost everywhere the latter is nonzero, so its integral against $\nu$ cannot vanish. The automatic zero at $p=0$ and the orders in (iii) therefore force $\nu=0$ for every $H$.
\end{proof}

\section{Shell designs, rationality and finiteness}\label{sec:rigidity}
A vector $v\in L$ is \emph{relevant} if the perpendicular bisector of $[0,v]$ supports a facet of $V(L)$. Relevant vectors of the same length form a shell. We show that universal stationarity forces the second moment of each shell to be isotropic.

\begin{theorem}\label{thm:rigid}
Let $L$ be universally stationary in dimension $n\ge2$. Each nonempty shell of relevant vectors, scaled to the unit sphere, is a spherical $2$-design. In particular the minimal vectors form a tight frame. In each dimension there are only finitely many universally stationary lattices up to similarity, each with a rational Gram matrix after scaling.
\end{theorem}

\begin{proof}
Let $H$ be symmetric and traceless. By the facet flux identity of Theorem~\ref{th:propertests}, universal stationarity implies
\[
               \sum_F \sqrt{h_F}\,(N_F^THN_F)\nu_F=0 ,
\]
where the sum is over facets, $N_F$ is the outward unit normal, $h_F$ the squared distance to the facet plane and $\nu_F$ the image of its area under $u=\|x\|^2$. Indeed the left side is a compactly supported measure annihilating all polynomials.

\emph{Isolating one shell.} Fix a level $h>0$. For a face $E$ of dimension $j>0$, the density $f_E$ of $\nu_E$ is analytic between levels by the face equations. Subtract the analytic continuation of its left branch at $h$ from its right branch. If $h_E=h$, the left branch is zero and polar coordinates in the affine hull give a right density of order $O((u-h)^{j/2-1})$. For a facet at this level the density is exactly
\[
             \frac{|S^{n-2}|}{2}(u-h)^{(n-3)/2}
\]
locally on the right. Its orthogonal foot $v/2$ is in the relative interior by the symmetry $x\mapsto v-x$ of the facet.

When $h_E\ne h$, the discrepancy from the left continuation is $O((u-h)^{(j-1)/2})$. We argue by induction on $j$. For edges, endpoint jumps contribute at most $O(1)$. For $j\ge2$, a sphere of positive radius in the affine hull meets the boundary in a set of surface measure zero. Polar coordinates and dominated convergence give continuity at $h$.

The face equation has analytic coefficients there. By induction the left branches of its boundary terms extend across $h$, with zero continuation for terms at level $h$. On the right each boundary discrepancy is at worst $O((u-h)^{(j-1)/2-1})$. Integration raises the exponent by one, as required.

Consequently the coefficient of $(u-h)^{(n-3)/2}$ in the facet sum after subtraction of its left continuation is a nonzero common factor times
\[
                  \sum_{v\ {\rm relevant},\ |v|^2=4h} v^THv .
\]
This must vanish for all traceless $H$. The second-moment matrix of the shell is therefore scalar. Since the shell is antipodal, its unit vectors form a spherical $2$-design.

\emph{From shell designs to finitely many forms.} Every minimal vector $v$ is relevant. By the triangle inequality and its equality case, the closed ball with diameter $[0,v]$ contains no lattice sites other than its two endpoints. Scale the minimum length to one and let $a$ count the minimal vectors. The identity $\sum_v vv^T=(a/n)I$ for this shell shows that it spans.
Choose a maximal-volume independent tuple $B$ of minimal vectors as columns. Its index $D$ in the lattice is at most $2^n/\vol(B_1^n)$ by Hadamard's inequality and disjoint open balls of radius $1/2$. For each minimal vector, $z=B^{-1}v$ lies in $D^{-1}\Z^n\cap[-1,1]^n$ by Cramer's rule and maximality. Thus
\[
             B^TB=(a/n)\Big(\sum_z zz^T\Big)^{-1}
\]
has only finitely many possibilities, all rational. There are only finitely many intermediate lattices between $B\Z^n$ and $D^{-1}B\Z^n$, each with a rational basis in the coordinates of $B$. This proves the theorem.
\end{proof}

\paragraph{An application in dimension six.}
Garber's matrix $Q_*$ has entries $Q_{15}=-1$, $Q_{12}=1+4y_*+2z_*$ and $Q_{34}=1+3y_*+z_*$. Rationality up to scale would force $y_*$ rational. The defining polynomial $f_y$ in \cite[\S10]{Garber} rules this out. Its leading coefficient is $1$ modulo $23$, and the values at $0,1,\ldots,22$ reduce to
\[
 16,11,16,21,14,2,22,19,22,9,7,6,14,12,22,4,1,3,6,19,11,5,14 .
\]
A rational root in lowest terms would have denominator prime to $23$ and yield a root modulo $23$. By Theorems~\ref{th:propertests} and~\ref{thm:rigid}, $\Lc$ is therefore stationary at only finitely many exponents. Since the minimizers converge to $\Lc$, they cannot stabilize for large $p$.

\section{Universal stationarity in dimensions two through four}\label{sec:stationary-new}

We classify universally stationary lattices in dimensions two through four and, for strictly obtuse superbases, in all dimensions. A lattice is \emph{strongly eutactic} if its shortest vectors, scaled to the unit sphere, form a tight frame.

\begin{theorem}\label{th:classified}
In dimensions two through four the following conditions are equivalent.
\begin{enumerate}
\item The lattice is universally stationary.
\item The lattice is strongly eutactic.
\item Its orthogonal automorphism group acts irreducibly on the ambient real vector space.
\end{enumerate}
The lists up to similarity are
\[
\begin{array}{c|l}
  n & \text{lattices}\\ \hline
 2 & \Z^2,\ A_2\\
 3 & \Z^3,\ A_3^*,\ A_3\\
 4 & \Z^4,\ A_4^*,\ A_2\perp A_2,\ A_2\otimes A_2,\ A_4,\ D_4 .
\end{array}
\]
The summands of $A_2\perp A_2$ have equal scale. Among lattices admitting a strictly obtuse superbase in dimension $n\ge2$, only $A_n^*$ is universally stationary.
\end{theorem}

Here $A_n$ consists of integer vectors in $\R^{n+1}$ of coordinate sum zero, and $D_n$ of integer vectors in $\R^n$ of even coordinate sum. Irreducibility implies universal stationarity, which implies strong eutaxy. To prove the superbase assertion we use all relevant shells. To close the chain of implications in low dimensions we verify the classical lists for strong eutaxy \cite[Table~8.1]{MV} and check irreducibility for each entry.

\begin{proof}[Proof of the superbase assertion]
For $p>0$ the first variation along $\exp(tH/2)L$ for symmetric traceless $H$ is
\[
 \frac p2 \int_{V(L)} |x|^{p-2}\,x^\top Hx\,\mathrm{d}x
\]
by \eqref{eq:firstvar}. Replacing $x^\top Hx$ by $xx^\top$ gives a matrix commuting with every automorphism. Its eigenspaces are invariant, so irreducibility makes it scalar. The trace pairing with $H$ thus vanishes, giving universal stationarity and hence strong eutaxy by Theorem~\ref{thm:rigid}. Both implications hold in every dimension.

A strictly obtuse superbase determines all relevant vectors. By Theorem~\ref{thm:rigid}, the relevant vectors of \emph{each} length in a universally stationary lattice form a tight frame. Summing $vv^\top$ over one vector per opposite pair in all relevant shells gives a scalar matrix. Their coordinates $z$ in a lattice basis therefore determine its Gram matrix up to scale,
\[
                  Q\ \propto\ \left(\sum_z zz^\top\right)^{-1}.
\]
Indeed the physical vectors are $Bz$ and $Q=B^\top B$.

Suppose $b_0,\ldots,b_n$ sum to zero, any $n$ form a basis, and $b_i^\top b_j<0$ for $i\ne j$. Let $T$ have these $n+1$ columns. To prove that every nontrivial subset sum $T\mathbf 1_S$ is relevant, expand
\[
  \left|Tz\right|^2=\sum_{i<j}(-b_i^\top b_j)(z_i-z_j)^2.
\]
A class modulo $2L$ fixes parities up to complementation. A binary representative minimizes every summand. Since all weights are positive, equality forces equal entries within parity groups and unit absolute differences across groups. Thus only two opposite subset sums minimize length in each nonzero class.

Indeed, $\pm v$ alone minimize length in $v+2L$ exactly when $0$ and $v$ alone are nearest to $v/2$. Local finiteness then gives a facet. Conversely, if $w\ne 0,v$ satisfies $\|v-2w\|\le\|v\|$, the inequalities for $w$ and $v-w$ imply the one for $v$. Equality for $v$ requires both constraints to be active and $w\cdot(v-w)=0$, so it cannot hold on a facet.

The two trivial subsets contribute zero. Pairing complementary subsets gives
\[
 \sum_{\{\pm v\}\ {\rm relevant}} vv^\top
   =\frac12\sum_{S\subseteq\{0,\ldots,n\}} T\mathbf 1_S\mathbf 1_S^\top T^\top
   =2^{n-2}TT^\top.
\]
Since $T\mathbf 1=0$ and $TT^\top$ is scalar, $T$ restricts to a similarity on $\mathbf 1^\perp$. The projected coordinate vectors generate $A_n^*$, proving necessity. Conversely, $A_n^*$ admits a strictly obtuse superbase and all coordinate permutations on $\mathbf 1^\perp$. In any nonzero invariant subspace, subtract a vector from its image under a transposition exchanging unequal entries. The result is a nonzero multiple of a coordinate difference, whose permutations span $\mathbf 1^\perp$. This proves irreducibility.
\end{proof}

\subsection{Independent verification of the low-dimensional list}

\begin{lemma}\label{lem:small-index-new}
Let $2\le n\le4$ and normalize the minimum length to one. If $n$ independent shortest vectors fail to form a lattice basis, then $n=4$ and the lattice is similar to $D_4$.
\end{lemma}
\begin{proof}
Write $b_i$ for the chosen vectors. In a nontrivial coset choose the representative $\sum_i t_i b_i$ modulo their $\Z$-span with $0\le t_i<1$. Round independently to eliminate cross terms in expectation. Let $X_i$ take values $0,1$ independently with means $t_i$. Each rounding error is a nonzero lattice vector, so
\[
  1\le \mathbb E\left|\sum_i(t_i-X_i)b_i\right|^2
      =\sum_i t_i(1-t_i)\le n/4 .
\]
Equality forces $n=4$, all $t_i=1/2$, and all sixteen signed half-sums to have norm one. Averaging their squared norms against products of distinct signs gives $b_i^\top b_j=0$ for $i\ne j$. Every nontrivial coset thus has the same representative. In these orthonormal coordinates the lattice is $\Z^4+\Z\mathbf 1/2$. Applying $(x,y)\mapsto(x+y,x-y)$ to both coordinate pairs gives a similarity onto $D_4$, since the image lies in $D_4$ and has covolume two.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:classified}]
Strong eutaxy implies that the shortest vectors span. Outside the exceptional case of Lemma~\ref{lem:small-index-new}, choose a basis $B$ of shortest vectors. Orient each shortest pair so its first nonzero coordinate is positive. Let $Z$ contain these $m$ columns, including $I_n$, and set $C=ZZ^\top$. Every maximal minor is $0$ or $\pm1$ since every independent tuple is a basis. Completing smaller square minors of the extra columns with identity columns gives the same bound. Thus $Z$ is totally unimodular with entries $0$ or $\pm1$.

Taking traces and using unit lengths, strong eutaxy gives $BCB^\top=(m/n)I_n$. Hence
\begin{equation}\label{eq:unit-test-new}
 B^\top B=(m/n)C^{-1},\qquad
 m\det(C-zz^\top)=(m-n)\det C\quad(z\text{ a column of }Z).
\end{equation}
By the determinant lemma the second identity tests whether $z$ has squared length one in this Gram matrix.

Starting with $I_n$, \texttt{tight4.py} considers the $(3^n-1)/2-n$ possible extra columns in lexicographic order. Given extra columns $A$, append a later column $v$ if every minor of $(A,v)$ involving $v$ has absolute value at most one. This condition passes to subsets, so the search visits each admissible subset exactly once. Retain frames whose columns all pass \eqref{eq:unit-test-new}. Even after a failed test, continue the search because adding columns changes the Gram matrix. In dimensions $2,3,4$ the node counts by increasing $m$ starting at $n$ are
\[
 (1,2),\qquad (1,10,24,16),\qquad
 (1,36,332,1224,2040,1416,200).
\]

Let $J_k$ be the all-ones matrix of order $k$, $u_{ij}=e_i+e_j$ and $\mathcal E_n=\{e_i-e_j:i<j\}$. The table lists each representative's extra columns and counts the retained frames in its orbit under the basis changes below.
\begin{center}
\small
\begin{tabular}{@{}c l l r r r@{}}
\toprule
$n$ & Extra columns & Type & $m$ & $\det C$ & Count\\
\midrule
2 & none & $\Z^2$ & 2&1&1\\
2 & $\mathbf 1$ & $A_2^*$ &3&3&2\\
3 & none & $\Z^3$ &3&1&1\\
3 & $\mathbf 1$ & $A_3^*$ &4&4&4\\
3 & $\mathcal E_3$ & $A_3$ &6&16&16\\
4 & none & $\Z^4$ &4&1&1\\
4 & $\mathbf 1$ & $A_4^*$ &5&5&8\\
4 & $u_{12},u_{34}$ & $A_2\perp A_2$ &6&9&12\\
4 & $\mathbf 1-e_1,\mathbf 1-e_2$ & excluded &6&12&48\\
4 & $u_{12},u_{34},u_{13},u_{24},\mathbf 1$ & $A_2\otimes A_2$ &9&81&216\\
4 & $\mathcal E_4$ & $A_4$ &10&125&200\\
\bottomrule
\end{tabular}
\end{center}
The script generates each orbit by adjacent coordinate swaps and replacements of a basis column $e_i$ by $\pm v$ with $v_i=\pm1$. An old column $u$ then has coordinate $\pm u_i/v_i$ in slot $i$ and $u_j-v_j u_i/v_i$ in slot $j\ne i$. After each step the script reorients and sorts the columns. These integral changes preserve \eqref{eq:unit-test-new} by congruence. The script checks that the orbits partition the retained frames.

For the single extra column $\mathbf 1$ one has $C=I_n+J_n$, giving the projected basis of $A_n^*$ up to scale. For $\mathcal E_n$ one has $C=(n+1)I_n-J_n$, giving the Gram matrix $(I_n+J_n)/2$ of a rescaled $A_n$. The two $A_2$ constructions give the direct sum and the tensor product, respectively, of two copies of $I_2+J_2$ for $C$. Here $A_2^*$ and $A_2$ are similar. In the excluded row the lower right block of $(m/n)C^{-1}$ is
$\left(\begin{smallmatrix}1&-1/2\\-1/2&1\end{smallmatrix}\right)$.
Thus $u_{34}$ also has unit length but is absent from the columns, contradicting completeness.

All listed shapes have irreducible symmetry groups. Signed permutations suffice for $\Z^n$ and $D_4$, and the permutation argument above applies to $A_n$. In the orthogonal sum, independent sign reversals split any invariant subspace along the two irreducible planes. Interchanging the planes forces both or neither to occur.

On the $A_2$ plane, an operator commuting with all coordinate permutations preserves the transpositions' difference lines. Transitivity gives the same eigenvalue on each, so the operator is scalar. On the tensor product, commutation with permutations on the first factor makes every block scalar. Commutation on the second makes the operator scalar, excluding nontrivial invariant orthogonal projections.
\end{proof}

\section{Dimension five and orthogonal products}\label{sec:five}

In dimension five, exactly two strongly eutactic classes fail universal stationarity. For $j\mid6$ let $A_5[j]$ be the intermediate lattice between $A_5$ and $A_5^*$ of index $j$ over $A_5$. In particular $A_5[1]=A_5$ and $A_5[6]=A_5^*$.

\begin{theorem}\label{th:five}
The universally stationary lattices in dimension five are precisely
\[
    \Z^5,\quad D_5,\quad D_5^*,\quad
      A_5[1],\quad A_5[2],\quad A_5[3],\quad A_5[6]
\]
up to similarity. Equivalently their orthogonal automorphism groups act irreducibly. There are exactly two other strongly eutactic classes.
\end{theorem}

We need only the count of nine strongly eutactic similarity classes \cite[Sections 3 and 6, especially pp.~12--13]{BM}. Footnote 5 there restores a class with twelve shortest pairs omitted from \cite{MV}. It suffices to distinguish the seven listed lattices and construct two more strongly eutactic classes that fail universal stationarity.

\begin{proposition}\label{prop:blocks}
Let $m=kr\ge6$, with $k,r\ge2$. Partition $m$ coordinates into $k$ blocks of size $r$. On $A_{m-1}$ use the squared norm
\[
 Q_r[x]=m\sum_i x_i^2-\sum_{\text{blocks }B}\left(\sum_{i\in B}x_i\right)^2 .
\]
This lattice is strongly eutactic and fails universal stationarity. In particular such counterexamples exist whenever $n+1$ is composite and $n\ge5$.
\end{proposition}
\begin{proof}
The shortest shell spans the space, but the next misses all block-constant directions. In the space of coordinate sum zero, block-constant vectors and those summing to zero in each block form orthogonal eigenspaces with eigenvalues $m-r$ and $m$ for $Q_r$. Roots $e_i-e_j$ have squared norm $2(m-1)$ across blocks and $2m$ within blocks. Other nonzero integral vectors of sum zero have Euclidean squared norm at least four, so $Q_r[x]\ge4(m-r)\ge2m$. Equality throughout requires $k=2$ and a block-constant vector of Euclidean squared norm four, impossible since then $r\ge3$.

The outer products of the cross-block roots, one per opposite pair, sum to the Laplacian of the complete multipartite graph. Its eigenvalues are $m$ on the block-constant subspace and $m-r$ on the within-block subspace, in reverse order to those of the metric. Conjugation by $Q_r^{1/2}$ thus makes the sum scalar, proving strong eutaxy.

Every within-block root is relevant. Otherwise the midpoint criterion gives $\|v-2w\|\le\|v\|$, splitting the root $v$ into nonzero $w$ and $v-w$ whose squared lengths sum to at most its own. This contradicts $2m<4(m-1)$. The relevant shell of squared norm $2m$ spans only the within-block subspace, violating Theorem~\ref{thm:rigid}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:five}]
Signed permutations act on the first three lattices, and coordinate permutations act on every $A_5[j]$. Indeed the dual modulo $A_5$ is cyclic of order six. In class $a$ its vectors have coordinates $z_i-a/6$ with $z_i\in\Z$ and $\sum z_i=a$. The subgroup of order $j$ selects the multiples of $6/j$. Irreducibility of these actions gives universal stationarity for all seven lattices.

To distinguish these shapes, let $s$ count shortest pairs, $\ell$ denote the squared minimum and $\Delta$ the Gram determinant after scaling the minimum to one. For $1\le a\le5$, balancing the integers $z_i$ gives squared minimum $a(6-a)/6$ in that coset, attained $\binom6a$ times. The zero class contributes the ordinary roots. Since $\det\operatorname{Gram}(A_5)=6$, this gives
\[
\begin{array}{c|rrrr}
 j &1&2&3&6\\\hline
 \ell&2&3/2&4/3&5/6\\
 s&15&10&15&6
\end{array}
\qquad\text{and}\qquad \Delta=\frac6{j^2\ell^5}.
\]
For $\Z^5,D_5,D_5^*$ the pairs $(s,\Delta)$ are $(5,1),(20,1/8),(5,1/4)$, respectively. Here $D_5^*=\Z^5+\Z\mathbf1/2$, whose half-integral vectors have squared norm at least $5/4$. Thus the seven shapes are distinct. Proposition~\ref{prop:blocks} for $m=6$ and $r=2,3$ gives two more strongly eutactic lattices with $s=12,9$, respectively. These exhaust the count, proving the theorem.
\end{proof}

\subsection{Which orthogonal products are stationary?}

\begin{theorem}\label{th:product}
Let $L$ be an orthogonal sum of lattices of dimension at most five, with arbitrary total dimension. Then $L$ is universally stationary exactly when it is an orthogonal sum of isometric copies of one of the following lattices at a common scale.
\[
\begin{gathered}
 \Z,\quad A_2,\quad A_3,\quad A_3^*,\quad
 A_4,\quad A_4^*,\quad D_4,\quad A_2\otimes A_2,\\
 D_5,\quad D_5^*,\quad A_5[j]\quad(j\mid6).
\end{gathered}
\]
Within this class, universal stationarity is equivalent to irreducibility of the orthogonal automorphism action.
\end{theorem}
\begin{proof}
We first show that universal stationarity passes to every factor. The Laplace transform of squared distance and the shortest-vector frame then give two invariants that distinguish the possible factors.

Write $L=\perp_i L_i$, with $d_i=\dim L_i$, and let $X_i$ be independent uniform points in their Voronoi cells. Then $X=(X_i)_i$ is uniform in the cell of $L$. By first variation at $p=2,4,\ldots$ and the exponential series, universal stationarity gives
\[
        \frac{\mathbb E[XX^T e^{-t\|X\|^2}]}{\mathbb E[e^{-t\|X\|^2}]}
                         =c(t) I\qquad(t\ge0).
\]
Independence cancels the other factors in each diagonal block, leaving the same identity with the same scalar $c(t)$. Differentiating at zero tests every polynomial in squared radius against $X_i^T H X_i$ for traceless $H$. Polynomial approximation forces the associated signed measure to vanish. Hence every integrable power is admissible, including those for $0<p<2$ since $|X_i^T H X_i|\le\|H\|\,\|X_i\|^2$. Each factor is therefore universally stationary.

Apply Theorems~\ref{th:classified} and~\ref{th:five}. Split each $\Z^n$ factor into lines and $A_2\perp A_2$ into its two planes. The block identities still hold. Put $Z_i(t)=\mathbb E[e^{-t\|X_i\|^2}]$. Traces give $-(\log Z_i)'/d_i=c(t)$, so $Z_i(t)^{1/d_i}$ is independent of $i$ by the initial value at zero. Since
\[
       Z_i(t)\sim (\pi/t)^{d_i/2}/\operatorname{covol}(L_i)
                     \qquad(t\longrightarrow\infty)
\]
by scaling the Gaussian integral, $\operatorname{covol}(L_i)^{1/d_i}$ is independent of $i$.

The product's shortest vectors span, so all factors have the same minimum. Scale it to one. Let $s_i$ count shortest pairs and $\Delta_i$ denote the Gram determinant of $L_i$. Tracing the shortest-vector frame on each block gives constant $s_i/d_i$. Since $\Delta_i$ is the squared covolume, $\Delta_i^{1/d_i}$ is also constant. The table lists exactly the cases where the first invariant leaves a choice.
\[
\begin{array}{c|l|l}
 s_i/d_i&\text{types}&\Delta_i^{1/d_i}\\ \hline
 1&\Z,\ D_5^*&1,\ (1/4)^{1/5}\\
 2&A_3,\ A_5[2]&(1/2)^{1/3},\ (16/81)^{1/5}\\
 3&D_4,\ A_5,\ A_5[3]&(1/4)^{1/4},\ (3/16)^{1/5},\ (81/512)^{1/5}
\end{array}
\]
The count for $A_2\otimes A_2$ is nine shortest pairs. In a basis of the first $A_2$, the squared norm is $\|x\|^2+\|y\|^2+\|x-y\|^2$ for $x,y\in A_2$, giving exactly eighteen shortest vectors. The remaining counts follow from the root and dual descriptions above. The second invariant separates the types in each row, so all factors are isometric. Conversely, independent sign reversals, irreducible actions on the factors and permutations of copies give an irreducible action on their sum.
\end{proof}

\clearpage
\section{Stationarity tests in dimension three}\label{sec:tests3}
Let $\Delta$ be the triangular lattice of minimum length one. We call $\Delta\perp s\Z$ a prism lattice of aspect ratio $s$. Its Voronoi cell is a regular hexagon times an interval. We list shapes up to similarity and normalize to unit covolume when evaluating $M_p$.

\begin{theorem}[Optimal two-order test]\label{th:order2station}
Let $L$ be a three-dimensional lattice.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item The stationary shapes for $M_2$ are precisely
\[
       \Z^3,\qquad A_3,\qquad A_3^*,\qquad
       \Delta\perp\sqrt{5/6}\,\Z .
\]
\item A lattice is universally stationary if and only if it is stationary for both $M_2$ and $M_4$. Exactly the first three shapes in \textup{(i)} pass both tests. No single order suffices. For every $p>0$ there is a unique $s>0$ for which $\Delta\perp s\Z$ is stationary for $M_p$, yet no prism lattice is universally stationary.
\item Stationarity at the $33$ orders $p_0+2j$, $0\le j\le32$, for any $p_0>0$, also implies universal stationarity. So does stationarity at any $55$ distinct positive orders. In the latter test an order counts $k$ times if all first variations and their exponent derivatives through order $k-1$ vanish there.
\end{enumerate}
\end{theorem}

Bourne, Cagnetti and Roper \cite[Section~7.1]{BCR} attribute the four critical shapes at order two to Barnes and Sloane \cite{BS} and prove existence of a stationary prism for every $p\ge1$. The main theorem of \cite{BS} concerns local minima. We derive the stationary list, including cases with zero conorms, from the Barnes--Sloane moment formula.

\subsection{The four candidates and the fourth-moment test}
\begin{proof}[Proof of Theorem~\ref{th:order2station}\textup{(i)} and \textup{(ii)}]
We split the stationarity equations into two cases according to whether the graph of positive conorms has a leaf. Only the prism needs a separate fourth-moment test.

\emph{Stationarity equations.}
A superbase $b_0,b_1,b_2,b_3$ of $L$ sums to zero, and any three vectors form a basis. Choose one minimizing $\sum_i\|b_i\|^2$, possible by discreteness. If $b_i\cdot b_j>0$, negating $b_i$ and adding the original $b_i$ to the two vectors other than $b_i,b_j$ preserves the superbase property and decreases the sum by $2b_i\cdot b_j$. Thus the minimizer is obtuse. Its conorms $p_{ij}=-b_i\cdot b_j$ for $i<j$ satisfy
\[
  p_{ij}\ge0,\qquad
  \left\|\sum_i t_i b_i\right\|^2
   =\sum_{i<j}p_{ij}(t_i-t_j)^2,\qquad t_0=0.
\]
Regard the six conorms as edge weights on four vertices. The Gram matrix is the weighted Laplacian with row and column zero deleted. Positive definiteness forces the positive edges to connect all vertices.

Put $P=\sum_e p_e$. The determinant $D=(\vol V(L))^2$ expands as $D=\sum_T\prod_{e\in T}p_e$ over spanning trees $T$. Define
\[
 W=2\sum_C\prod_{e\in C}p_e+
   \sum_{i=0}^3\left(\prod_{e\ni i}p_e\right)\left(\sum_{e\not\ni i}p_e\right),
\]
where $C$ runs over the three unoriented four-cycles. For $\widehat L=D^{-1/6}L$ the formula of Barnes and Sloane \cite[Theorem~2, (4)]{BS} reads
\[
              12 M_2(\widehat L)=(DP+W)D^{-4/3}.
\]
Their normalized second moment per coordinate is $M_2(\widehat L)/3$.

With subscripts denoting partial derivatives in the weights, stationarity requires
\[
 F_e:=D+W_e-U D_e=0,\qquad U=\frac{DP+4W}{3D}.
\]
Indeed, the derivative of $12 M_2(\widehat L)$ in $p_e$ is $D^{-4/3}F_e$. At $p_e=0$ the formula gives only the right derivative, but the Gram matrix remains positive definite on both sides. Cholesky factorization and normalization give a smooth curve of unit-covolume lattices. By stationarity and Section~\ref{sec:variation} the moment has zero derivative along this curve, so even a missing edge imposes an equation.

\medskip
\noindent\emph{Graphs with a leaf.}
A connected graph on four vertices with a leaf is either a tree or a triangle with a pendant edge. On a tree, $W=W_e=0$ and $D_e=D/p_e$ for every positive edge. Thus all three weights equal $U$. The edge differences are independent integer coordinates because summing along paths from vertex zero recovers the $t_i$. This gives the simple cubic lattice.

For a triangle with weights $r,s,t$ and pendant weight $k$, set $B=rs+rt+st$. Then $D=kB$ and $W=krst$. The equations for $k$ and $r$ give
\[
             U=k+\frac{rst}{B}=r+\frac{2st}{s+t},
\]
with the last equality valid cyclically. Hence $U>\max(r,s,t)$. Since $F_r-F_s=k(t-U)(s-r)$, cyclic comparison gives $r=s=t=A$, say. The first equality yields $k=5A/3$. Anchoring at the attachment vertex gives the triangle Gram matrix
$A\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)$
and an orthogonal coordinate of squared length $k$. The squared planar minimum is $2A$, so the squared aspect ratio is $k/(2A)=5/6$.

\medskip
\noindent\emph{Minimum degree at least two.}
Relabel the vertices so that $x=p_{01}$ is the smallest of all six weights, including zeros. Write
\[
 y=p_{23},\qquad(a,b,c,d)=(p_{02},p_{03},p_{12},p_{13}).
\]
Each vertex is incident to at most one missing edge. Hence if $x=0$, only the opposite edge can also be missing. In either case $a,b,c,d>0$. Put $S=a+b+c+d$ and $T=ab(c+d)+cd(a+b)$. Expanding $D,W$ gives
\[
\begin{aligned}
 D&=T+x(a+c)(b+d)+y(a+b)(c+d)+xyS,\\
 W&=2abcd+(x+y)T+xy\{2(ad+bc)+ab+cd+ac+bd\}.
\end{aligned}
\]
By minimality of $x$, a sum of squares will force $a=b$ and $c=d$. Set
\[
 E=U-y,\qquad R=(c+d)(E-x)-2cd,\qquad
 R'=(a+b)(E-x)-2ab.
\]
We first show that $R,R'>0$. Substituting $U D_y=D+W_y$ gives
\[
\begin{aligned}
 R D_y={}&2ab(c+d)^2+x(c+d)\{2ab-x(a+b)\}\\
          &+x\{2(ad^2+bc^2)-x(c+d)^2\}.
\end{aligned}
\]
Here $D_y=(a+b)(c+d)+xS>0$. Since $a,b\ge x$, the first expression in braces is nonnegative and the second is at least $x(c-d)^2$. The leading term is strictly positive. Interchanging vertices $0,1$ gives $R'>0$, and $R>0$ implies $E>0$.

Now put $u=a-b$ and $v=c-d$. Subtracting the equations in pairs yields
\[
 F_a-F_b=Ru+xE(u+v),\qquad F_c-F_d=R'v+xE(u+v).
\]
Multiplying by $u,v$, respectively, and adding gives
$Ru^2+R'v^2+xE(u+v)^2=0$. Thus $a=b=A$ and $c=d=C$.

Write $H=A+C$. The equation $F_y=0$ reduces to
$(U-y-H)D_y=4xAC$, so $U\ge y+H$. Furthermore,
\[
  0=F_y-F_x=U(A-C)^2+(y-x)(2HU-H^2-4AC).
\]
The last factor is at least $(A-C)^2+2Hy$. Since $y\ge x\ge0$, both terms are nonnegative. The first forces $A=C$. If $y>x$, the second would be strictly positive. Thus $x=y$, and substitution gives
\[
             U=x+2A+\frac{xA}{A+x},\qquad
             0=F_a-F_x=x^2(A-x).
\]
If $x=0$, the positive edges form an equal-weight four-cycle. Its cyclically oriented differences run through all integer four-tuples of sum zero, giving $A_3$. If $x=A$, all six weights coincide. The Gram matrix $A(4I_3-\mathbf1\mathbf1^T)$ is proportional to that of three coordinate vectors projected onto $\mathbf1^\perp\subset\R^4$, giving $A_3^*$.

\medskip
\noindent\emph{The fourth moment excludes the prism.}
The three cubic lattices are universally stationary by Theorem~\ref{th:classified}. To test the remaining candidate, put $h=\sqrt{5/6}$ and consider the fixed-covolume family
\[
 L(t)=\diag(e^t,e^t,e^{-2t})(\Delta\perp h\Z),\qquad
 m_p(t)=\mu_p(L(t)).
\]
Normalization multiplies $m_p$ by a positive factor independent of $t$. At each $t$, averaging a traceless symmetric matrix over the hexagon rotations and horizontal reflection gives a multiple of $\diag(1,1,-2)$, the generator of this deformation. Averaging preserves the linear first variation \eqref{eq:firstvar}, so full stationarity is equivalent to $m_p'(t)=0$.

At $t=0$ choose independent uniform points in the hexagon and the interval. Let $X,Y$ be their squared distances from the respective centers. Scaling gives
\[
                  m_p(t)=\E (e^{2t}X+e^{-4t}Y)^{p/2}.
\]
The hexagon has apothem $1/2$. One of its six congruent triangles has coordinates $(r/2,rs/(2\sqrt3))$, $0\le r\le1$, $-1\le s\le1$, with Jacobian $r/(4\sqrt3)$. Uniform integration over this triangle and the interval $[-h/2,h/2]$ gives
\[
 \E X^j=\frac{4^{-j}}{j+1}\int_0^1(1+s^2/3)^j\dd s,\qquad
 \E Y^j=\frac{(h/2)^{2j}}{2j+1}\qquad(j=1,2).
\]
In particular
\[
 \E X=\frac5{36},\quad \E X^2=\frac7{270},\quad
 \E Y=\frac5{72},\quad \E Y^2=\frac5{576}.
\]
Thus $m_2'(t)=2e^{2t}\E X-4e^{-4t}\E Y$ vanishes precisely at $t=0$. This verifies the remaining candidate and proves \textup{(i)}. At this same prism,
\[
 m_4'(0)=4\bigl(\E X^2-(\E X)(\E Y)-2\E Y^2\bigr)
         =-\frac7{1620}.
\]
Thus only the three cubic shapes pass both tests, and no prism in this family is universally stationary.

\medskip
\noindent\emph{Why one order cannot suffice.} Fix $p>0$. The bounds $m_p(t)\ge e^{pt}\E X^{p/2}$ and $m_p(t)\ge e^{-2pt}\E Y^{p/2}$ imply that $m_p$ tends to infinity at both ends. For $a=e^{2t}X$ and $b=e^{-4t}Y$,
\[
             \frac{\dd^2}{\dd t^2}\log(a+b)=\frac{36ab}{(a+b)^2}>0
             \quad\text{almost surely}.
\]
Thus $(a+b)^{p/2}$ is strictly convex in $t$ almost surely, and so is its expectation. Section~\ref{sec:variation} gives differentiability of $m_p$ even for $0<p<1$. The unique minimum is therefore the only stationary point. As the aspect ratio $s=he^{-3t}$ runs bijectively through $(0,\infty)$, this proves \textup{(ii)}.
\end{proof}

\subsection{A measure on the facets}
For Theorem~\ref{th:order2station}\textup{(iii)} we may restrict each variation to three facet pairs at most. For shifted orders we bound the decay of a Cauchy transform. For arbitrary orders we count sign changes of the same signed measure. The first argument also gives a test at $2,4,\ldots,52$ independent of the second-moment formula.

Fix an obtuse superbase and put $p_{ij}=-b_i\cdot b_j$. By Section~\ref{sec:permut}, each facet normal is proportional to a cut vector $v_I=\sum_{i\in I}b_i$. Zero weights remove generators by continuity. A positive generator contributes an edge of direction $ij$ to the facet exactly when both labels lie on the same side of the cut, equivalently when the generator is perpendicular to $v_I$. Distinct positive generators retain distinct directions under the invertible map in \eqref{eq:zonotope}.

Let $\nu$ be a linear combination of the radial facet measures in Theorem~\ref{th:propertests}, with constant weight on each facet, and $F=\nu'$ its distributional derivative in squared radius $u$. Write $h,g,v$ for squared distances to a facet plane, an edge line and a vertex, respectively. Let $\mathcal H,\mathcal V$ collect the selected facet levels and all vertex levels. Put $m=|\mathcal H|$, $b=|\mathcal V|$, and let $r_0$ count distinct edge directions on the selected facets. Assume $m>0$.
\begin{lemma}\label{lem:ordersource}
We have $m\le7$, $b\le3$ and $r_0\le6$. The finite signed measure $F$ consists of atoms supported on $\mathcal H$ and a density of the form
\[
 \sum_{i=1}^{r_0}
 \left(\sum_{h\in\mathcal H_i}\frac{c_{ih}}{u-h}\right)
 \sum_{\substack{v\in\mathcal V\\v>g_i}}
 d_{iv}\,\frac{\mathbf1_{(g_i,v)}(u)}{\sqrt{u-g_i}},
 \qquad 
 \mathcal H_i\subseteq\{h\in\mathcal H:h<g_i\}.
\]
A summand is zero outside its indicated support. The coefficients are real and the $g_i$ may repeat.
\end{lemma}

\begin{proof}

There are at most seven cut pairs and six generator directions. For positive weights, the $24$ orderings give the vertices by Section~\ref{sec:permut}. Cyclic shifts translate the nearest-site simplex and reversal negates it up to translation, giving at most $24/(4\cdot2)=3$ squared radii. The bound persists as weights vanish, since maximizers of a linear functional exposing a unique limiting vertex converge to it.

For a facet $A$ let $W_A(u)$ denote its area inside the ball of squared radius $u$. The density $W_A'$ jumps by $\pi$ at $h_A$ since the foot lies in the relative interior. For $u>h_A$ it equals half the angular measure of the arcs inside the polygon and is continuous since each circle meets the boundary finitely often. Away from the levels, each of the $m_E(u)$ intersections with an edge $E$ on a line of level $g_E$ removes angle at rate
\[
  \frac{\mathrm d}{\mathrm du}
    \arccos\sqrt{\frac{g_E-h_A}{u-h_A}}
  =\frac{\sqrt{g_E-h_A}}{2(u-h_A)\sqrt{u-g_E}}.
\]
Here $g_E>h_A$ and the formula applies only for $u>g_E$. Thus each incidence contributes
$-m_E(u)\sqrt{g_E-h_A}/(4(u-h_A)\sqrt{u-g_E})$
to $W_A''$, besides the facet jump. All singularities are locally integrable.

We show that $m_E$ depends only on the edge direction. Project an interior point of $E$ onto the perpendicular plane $U$. Two independent active site vectors lie in $U$, and the projection satisfies all planar inequalities. It is therefore a Voronoi vertex of $L\cap U$. For direction $ij$ the complementary superbase vectors span $U$ and generate $L\cap U$.

The planar vertices form one orbit under lattice translations and negation. For a hexagon, the obtuse-superbase diagonal splits a basis parallelogram into two centrally opposite empty triangles. For a rectangle, translations suffice.

A translation between planar vertices maps their nearest-site sets onto each other. Since the target set contains zero, the translation subtracts a site nearest to the first vertex. This site ties with zero along the entire segment above that vertex. Translation thus maps the first segment into the second, and the inverse gives equality. Negation also preserves the cell. These maps preserve height up to sign, and the planar vertices have equal norm.

At signed height $t$ the squared norm is $g_i+t^2$. Split the height interval at zero if necessary. Away from endpoints, $m_E$ is a linear combination of $\mathbf1_{(g_i,v)}$ for the two endpoint levels. Sum over incidences with signed facet weights and probability normalizations.
\end{proof}
\subsection{A bound on vanishing at infinity}

Each vanishing moment removes a term of the Cauchy transform at infinity. Clearing the facet poles leaves integrals indexed by edge directions. For $a=0$ or $a>1$ let
\[
 T_a(x)=\int\frac{u^a}{x-u}\,\dd F(u),\qquad
 P(x)=\prod_{h\in\mathcal H}(x-h),\qquad A(x)=P(x)T_a(x),
\]
initially for $x$ larger than the support and all face levels. Write $d=m-1$. Partial fractions in Lemma~\ref{lem:ordersource} give
\begin{equation}\label{eq:ordercauchy}
 A(x)=P_0(x)+\sum_{i=1}^r P_i(x)J_i(x),\qquad
 J_i(x)=\sum_{v>g_i} e_{iv}\int_{g_i}^v
 \frac{u^a}{(x-u)\sqrt{u-g_i}}\dd u ,
\end{equation}
where $v\in\mathcal V$, $r\le r_0\le6$ and all polynomial degrees are at most $d$. Indeed
$1/((u-h)(x-u))=(1/(u-h)+1/(x-u))/(x-h)$.
At each level $g_i$ choose a basis among the polynomials $P_i$ and combine the corresponding $J_i$ accordingly. The functions $f_i(x)=P_i(x)/\sqrt{x-g_i}$ are linearly independent over the constants. Continuation around each level reverses only that group's signs, isolating it in any relation. Within each group independence holds by construction.

\begin{lemma}\label{lem:orderjet}
Suppose the first $K$ moments of $u^a\dd F$ vanish, starting at degree zero. Then $F=0$ if
\[
 K>(r+1)d+r\bigl(b+\mathbf1_{\{a>1\}}\bigr).
\]
\end{lemma}
\begin{proof}
Expanding the kernel gives $A=O(x^{d-K})$ at infinity. If $r=0$, this forces the polynomial $A$ to vanish. For $r>0$ we eliminate the integrals in \eqref{eq:ordercauchy}. The resulting rational function must vanish by a degree bound. We then use the same decay estimate to exclude nonzero solutions of the homogeneous equation.

To eliminate the integrals, use the differential operator
\[
 \mathcal L[B]=
  \left(\prod_{i=1}^r(x-g_i)^{r+1/2}\right)
  \operatorname{Wr}(f_1,\ldots,f_r,B)
 =\sum_{j=0}^r a_j(x)B^{(j)}(x).
\]
Rows record successive derivatives. Scaling the first $r$ columns by their respective factors makes their entries polynomial. We claim
\begin{equation}\label{eq:orderdeg}
 \deg a_j\le rd+j.
\end{equation}
Before scaling, put the $f_i$ in echelon form at infinity by invertible constant column operations. Each has a convergent series in $1/x$ times $x^{d-1/2}$, so the distinct leading exponents sum to at most $r(d-1/2)-\binom r2$. For the cofactor of $a_j$, differentiation subtracts $\binom{r+1}2-j$. Adding $r(r+1/2)$ from the prefactor proves \eqref{eq:orderdeg}. The Vandermonde in the leading exponents gives a nonzero Wronskian for the first $r$ functions.

For a single integral $J$ in \eqref{eq:ordercauchy}, write $g=g_i$ and $w(u)=u^a/\sqrt{u-g}$. Direct integration of the derivative of $u(u-g)w(u)/(x-u)$ yields
\[
 J'+\left(\frac{1}{2(x-g)}-\frac a x\right)J
 =
 -\frac{(a+1/2)\int_g^v w(u)\dd u+v^{a+1}\sqrt{v-g}/(x-v)}
 {x(x-g)}.
\]
When $a=0$ the right side simplifies to $-\sqrt{v-g}/((x-g)(x-v))$, with no pole at zero. Denote the corresponding linear combination of right sides by $R_i$. Thus
\[
 (x^{-a}\sqrt{x-g_i}J_i)'=x^{-a}\sqrt{x-g_i}R_i.
\]
We claim that $B=x^a\mathcal L[x^{-a}A]$ is rational with poles of order at most $r$, confined to $\mathcal V$ and, for $a>1$, the origin.

In the last Wronskian column apply the product rule to $x^{-a}P_iJ_i=f_i(x^{-a}\sqrt{x-g_i}J_i)$. Terms in which all derivatives fall on $f_i$ give a duplicate column. After multiplication by $x^a$, the remaining terms in row $j$ are rational with denominator dividing
\[
 (x-g_i)^j x^{j\mathbf1_{\{a>1\}}}
 \prod_{v\in\mathcal V,\ v>g_i}(x-v)^j .
\]
For term $i$ the apparent pole at $g_i$ cancels. Indeed, $R_i$ has at most a simple pole there, so locally $x^{-a}\sqrt{x-g_i}R_i$ is $(x-g_i)^{-1/2}$ times a holomorphic function. Termwise integration writes $J_i$ as a multiple of $x^a/\sqrt{x-g_i}$ plus a holomorphic function. The singular part duplicates a column and vanishes. The remaining last column is holomorphic, and the prefactor clears the first $r$ columns. A direction other than $i$ may still have an endpoint at $g_i$. The polynomial $P_0$ can introduce a pole only at zero.

By \eqref{eq:orderdeg} we have $B=O(x^{(r+1)d-K})$ at infinity. Clearing the stated poles leaves a polynomial tending to zero. Thus $B=0$.

We now exclude nonzero homogeneous solutions. On a ray at infinity, $x^{-a}A$ is a constant linear combination of the $f_i$. If nonzero, replacing a suitable $f_i$ by $x^{-a}A$ in the $r$-column Wronskian multiplies it by a nonzero constant. Before replacement, multiplying this Wronskian by $\prod_i(x-g_i)^{r-1/2}$ gives a nonzero polynomial. After replacement, put the other $r-1$ columns in echelon form at infinity. The scaled Wronskian is then
\[
 O\left(x^{\,r(r-1/2)+(r-1)(d-1/2)-\binom{r-1}2+d-K-a-\binom r2}\right)
 =
 O\left(x^{rd+r-1/2-K-a}\right).
\]
This tends to zero since $b\ge1$, a contradiction. Thus $A=0$ and all moments of the compactly supported signed measure $u^a\dd F$ vanish. Polynomial approximation gives $F=0$ since the support avoids zero.
\end{proof}

\subsection{Controlling sign changes as new directions appear}
Count \emph{sign pieces} by the longest alternating sequence of nonzero signs at increasing arguments. Ignore zero gaps and finitely many specified exceptional points. The zero function has no sign pieces. For a measure take the signs of its atoms at their locations and of its density elsewhere.

To carry the count across intervals as directions enter, take a positive integer $m$ and use a block of $m$ functions at each distinct real level $g$,
\[
                   (u-g)^{j-1/2},\qquad 0\le j<m .
\]
Each block is active only to the right of $g$. On a fixed interval, order the active blocks arbitrarily and use decreasing powers within each. All initial Wronskians are nonzero. For distinct $g_i$ the Wronskian of the powers $(u-g_i)^{m-3/2}$ equals a nonzero constant times their product and the Vandermonde in $(u-g_i)^{-1}$. Divide by the parameter Vandermonde within each block and let its parameters coalesce. This gives successive derivatives in $g$ with nonzero Wronskian, also for a final partial block of decreasing powers.

Name the functions $f_1,\ldots,f_N$, choosing signs successively so $W_j=\operatorname{Wr}(f_1,\ldots,f_j)>0$ for each $j$, with $W_0=1$. For any output $y$ in their span, form
\[
 D_j y=\frac{\operatorname{Wr}(f_1,\ldots,f_j,y)}{W_{j+1}},
 \qquad 0\le j<N .
\]
Differentiating the quotient and expanding the Wronskian minors gives
\[
 (D_jy)'=\frac{W_jW_{j+2}}{W_{j+1}^2}\,D_{j+1}y\qquad (0\le j<N-1),
\]
and $D_{N-1}y$ is constant. Let $V$ count variations in the ordered signs of the $D_j y$ where none vanish. As $u$ increases, each sign change of $y$ costs at least one variation in $V$.

When a consecutive string of entries vanishes, successive integration with positive factors makes their signs just to the right agree with the next nonzero entry. Just to the left they alternate back from that entry. A preceding entry can offset at most one lost variation, and a string starting at $D_0$ has no such offset. Thus $V$ never increases for fixed coefficients. We justify generic nonvanishing below.

\begin{lemma}\label{lem:order2budget}
Start with $r\ge1$ blocks. Until the derivative sequence is reset, the number of sign pieces of a piecewise output is at most $mr$ plus the following charges.
\begin{enumerate}
\item At a new level $g$, prepend its block and add any combination of that block to the old output. Charge $2m$.
\item At a regular point, change coefficients only in the first $k$ columns. Charge $2\lceil k/2\rceil$.
\end{enumerate}
At a reset one can freely reorder the blocks and start a separate count.
\end{lemma}

\begin{proof}
Initially we have one piece and at most $N-1$ variations, giving a bound of $mr$. At each transition we bound the increase in $V$ plus any sign change across the transition.

At a regular change, rows from $D_k$ onward annihilate the modified columns and retain their signs. If a common suffix survives, the increase in variations plus the step between leading signs is even and at most $k+1$. Indeed, follow one sequence to the common suffix, return along the other and join the leading signs. This closed walk changes sign an even number of times. If $k=N$, the increase plus that step is at most $k$. This proves the second charge.

Consider an insertion and put $s=u-g$. Let $\beta$ run over the new exponents $-1/2,1/2,\ldots,m-3/2$. For $j\ge0$ the leading term of the Wronskian of the $m$ new columns followed by $j$ old analytic columns is the Wronskian of the new columns times
\[
 s^{-mj}\,\operatorname{Wr}(\text{old columns})(g)
 \,\prod_{q=0}^{j-1}\prod_\beta(q-\beta),
\]
provided the old Wronskian at $g$ is nonzero. Expand the old columns in Taylor series. The smallest total degree uses powers $0,\ldots,j-1$, and the Vandermonde for these powers cancels the Taylor factorials. The remaining cross factors give the displayed product.

Use the old signed basis and normalize the new block to have positive initial Wronskians. To normalize the subsequent initial Wronskians, multiply old column $j+1$ by
\[
       \epsilon_j=\operatorname{sign}\prod_\beta(j-\beta)
                    =(-1)^{\max(0,m-1-j)}.
\]
The row $D_{m+j}$ annihilates the new part of the output. Using the old output as last column in the expansion gives the sign on the right as $\epsilon_j$ times that of $D_jy$ on the left. The surviving suffix thus gains at most $m-1$ variations. The first $m$ entries contribute at most $m$ more and the insertion itself at most one sign change. This proves the first charge.

To handle zeros, fix finitely many strict sign witnesses away from transitions. Perturb initial, entering and modified coefficients generically while preserving the witnesses. At each stage the coefficients range freely. Requiring nonzero old Wronskians with the output column at regular changes and immediately before insertions thus excludes only finitely many proper linear subspaces. Also require the last coefficient on each interval to be nonzero. Near insertions, convergent expansions in half-integer powers with finite pole orders give definite one-sided signs for every nonzero row. Hence the generic bound applies to the original witnesses.
\end{proof}

Multiply the density by $\prod_{h\in\mathcal H}(u-h)$. Above its line level, each direction now contributes a polynomial of degree at most $m-1$ divided by $\sqrt{u-g_i}$. This is one block, with coefficients changing only at line or vertex levels.

Restoring signs and atoms costs at most one sign piece per selected facet level. In an alternating witness sequence for the original measure, delete the witness at $h$ if present and reverse signs on one side of $h$. If the atom was used, its two neighbors had equal signs and now alternate. Otherwise at most one alternation is lost. This local bound holds for any sign sequence, so we may repeat the operation at successive levels.

\subsection{Traceless variations supported on few facets}
\begin{proof}[Proof of Theorem~\ref{th:order2station}\textup{(iii)} and the independent even-order test]
We first reduce the flux formula \eqref{eq:facet-flux} of Theorem~\ref{th:propertests} to variations involving at most three opposite facet pairs and five edge directions.

Let $v_i$ represent the seven cuts of an obtuse superbase, one sign per cut. The index $i$ runs over four singleton and three pair cuts. For symmetric $H$ put $\lambda_i=v_i^THv_i$. The map $H\mapsto\lambda$ has rank six since the three basis values and three pair-sum values determine every entry by polarization. Its only relation up to scale is
\[
                 \sum_{\rm singletons}\lambda_i
                    =\sum_{\rm pairs}\lambda_i.
\]
This follows by expanding the pair sums and using $\sum_i b_i=0$. Since every coefficient is nonzero, every proper subset of rows is independent. Retain the cuts that give facets. At order zero the flux formula says that tracelessness is equivalent to
\[
                  \sum_{\rm retained} q_i\lambda_i=0,\qquad
                  q_i=\frac{\text{area of one facet of pair }i}{\|v_i\|}>0 .
\]
Indeed, opposite facets contribute equally to the boundary integral.

If a cut is missing, every vector satisfying this equation on the retained rows comes from a traceless matrix. Vectors supported on two rows span this space. Any two cuts use at most five directions. Indeed, direction $ij$ requires both labels on one side of the cut. A singleton thus uses the edges of a triangle and a pair cut two disjoint edges, with some directions possibly absent.

Suppose all seven cuts give facets. Fix a pair cut $P$. Its two edges form a matching whose complement is a four-cycle. Choose a spanning tree of this cycle. For each tree edge $ij$ take a vector supported on singleton rows $i,j$ and pair row $P$, satisfying both relations. Choose its coordinates from any nonzero solution of
\[
                  (q_i+q_P)\lambda_i+(q_j+q_P)\lambda_j=0,
            \qquad\lambda_P=\lambda_i+\lambda_j .
\]
The three vectors are independent. In any relation, a leaf row isolates its incident edge with nonzero coefficient. Delete the leaf and repeat. The vector for $ij$ omits direction $ij$ since neither singleton triangle contains it and $ij$ lies outside the matching.

For each remaining pair cut $Q$, take a vector supported on $P,Q$ and a fixed singleton, satisfying both relations with $\lambda_Q=1$. This is possible since the columns for $P$ and the singleton are independent. Each support omits a direction because the two matchings cover only two edges incident to the singleton label. Each new vector alone uses its remaining pair cut, so the five vectors are independent and span the kernel. Variations vanishing on all retained rows have zero flux, so these sparse variations suffice.

For each such variation write $\nu$ for the signed facet measure of Theorem~\ref{th:propertests} and $F=\nu'$ for its distributional derivative. By Lemma~\ref{lem:ordersource}, $F$ uses at most three facet levels, five directions and three vertex levels. Integrating by parts and using the compact support and zero mass of $\nu$ gives
\[
 \int \mathrm d F=\int u\,\mathrm d F=0,\qquad
 \int u^{1+p/2}\,\mathrm dF=-(1+p/2)\int u^{p/2}\,\mathrm d\nu .
\]
For $2,4,\ldots,52$ the two automatic zeros give $28$ consecutive vanishing moments starting at degree zero, exceeding the bound $(5+1)(3-1)+5\cdot3=27$ of Lemma~\ref{lem:orderjet}. For the shifted list take $a=1+p_0/2$ in that lemma. Now $33>(5+1)(3-1)+5\cdot4$. Both tests force $F=0$ and hence $\nu=0$ by compact support.

For arbitrary orders let $m\le3$ count selected facet levels and $r\le5$ selected directions. Assume $m,r>0$, since a zero output needs no further test. Multiply the density by $\prod_{h\in\mathcal H}(u-h)$ and restart the sign count at each distinct vertex level. Let $s$ count the directions whose line levels lie strictly below the first vertex level.

Before that level the initial block costs half as much as a later insertion, giving at most $m(2s-1)$ pieces if $s>0$, and none otherwise. Between the first two vertex levels Lemma~\ref{lem:order2budget} gives at most $ms+2m(r-s)$ pieces. We may keep zero coefficients, group equal line levels and count blocks entering at a left endpoint as initial blocks. The two intervals contribute at most $m(3r-1)$ pieces.

A third interval requires three distinct vertex levels, hence a strictly obtuse superbase. A zero conorm would identify the limiting vertices of two permutations differing by an adjacent swap of its labels. These permutations belong to distinct cycles, leaving at most two levels since every limiting vertex comes from a permutation.

For positive weights, swapping adjacent labels $i,j$ gives an edge joining the two cyclic orders modulo reversal in which $ij$ is adjacent. Above the second vertex level only the four sides of the cycle at the greatest vertex level can remain active. Their other endpoints and hence their line levels lie at or below the second level. Thus all remaining blocks are present from the start of this interval, giving at most $4m$ pieces.

Sum over the open intervals before restoring signs and atoms. This counts each of the at most $m$ facet levels only once, even if it coincides with a vertex level. The total is at most
\[
                         m(3r+4)\le57
\]
sign pieces. Hence a nonzero $F$ has at most $56$ sign changes. By the exponential-polynomial argument of Theorem~\ref{th:propertests}, the function $z\mapsto\int u^z\,\mathrm d F$ has at most that many real zeros counted with multiplicity.

Atoms require one adjustment. If the density on both sides of an atom has sign opposite to the atom, impose a double zero there. Use a simple zero for a single sign change. The resulting function vanishes at separating atoms and has the required signs elsewhere, so its integral has strict sign whenever the density is nonzero. For a purely atomic measure place the separators in the gaps. The automatic zeros at $0,1$ and $55$ further zeros force $F=0$.

This proves universal stationarity in all three cases. Theorem~\ref{th:classified} gives the classification.
\end{proof}
\section{The two limiting directions in dimension six}\label{sec:drift}
Garber \cite[Theorem~1.2 and Sections~3 and 10]{Garber} proves that the optimal covering is unique and generic. Theorem~\ref{thm:generic} therefore gives a unique minimizer for each problem near the limit. To find the two tangents in Theorem~\ref{thm:6}, we compute the volume near each deepest hole above a given distance threshold. Integrating these volumes gives the leading terms of $M_p$. Evaluating them at a single radius gives $U_r$.

\paragraph{Reduction by symmetry.} In the marked trace chart of Section~\ref{sec:general}, both minimizers lie in the three-dimensional space fixed by the subgroup in Proposition~\ref{prop:six-cert}. Write $h$ for the coordinates of $H$ in a Frobenius-orthonormal basis of this space. The parameters in Appendix~\ref{sec:certificate}, centered at $Q_*$, give another analytic chart modulo scaling.

At a fixed point, the differential of an invariant objective takes the same value on a tangent vector and on its group average. The average lies in the fixed space. Thus stationarity there implies full stationarity whenever the full differential exists.

Let $a_i(h)$ denote the squared circumradius, after covolume normalization, of a simplex in maximal orbit $i$. At the covering, $a_i(0)=R_0^2$ for all three orbits. We will distinguish the two tangents by comparing how the three radii split.

\subsection{The volume near an isolated deepest hole}
Consider a Delaunay simplex with sites $v_0,\ldots,v_n$ in the unit-covolume lattice, circumcenter $c$ and squared circumradius $a$. Near $c$ only these sites can be nearest. The squared distance to the lattice at $c+x$ is
\[
 a-2\max_j(v_j-c)\cdot x+|x|^2 .
\]
A generic deepest hole $c$ lies inside the simplex, since otherwise separation gives a direction of strictly increasing squared distance. Thus the barycentric coordinates $\lambda_j$ of $c$ are positive. The nearest sites and positivity persist nearby in shape space. Modulo translations the three orbits of Proposition~\ref{prop:six-cert} give $3\cdot120=360$ holes, counting both members of each opposite pair.

Put $D=\{x:2\max_j (v_j-c)\cdot x\le1\}$. If $W$ is the edge matrix of the simplex, then
\[
 \vol D=\frac{1}{2^n n!|\det W|\prod_{j=0}^n\lambda_j}.
\]
Indeed, set $y_j=2(v_j-v_0)\cdot x$ and then $z_j=1+\sum_{k\ge1}\lambda_k y_k-y_j$ for $j\ge1$. The absolute Jacobians are $2^n|\det W|$ and $\lambda_0$, respectively. The image is the simplex $z_j\ge0$, $\sum_{j\ge1}\lambda_j z_j\le1$.

Fix a small neighborhood of the hole. For small $s\ge0$, the part where the squared distance exceeds $a-s$ has volume
\begin{equation}\label{eq:cap}
 s^n C(s,h),\qquad C(0,h)=\vol D ,
\end{equation}
where $C$ is analytic near $s=0$. To see this, write $x=t d$ with $d$ on a facet of $D$. The small root of $t-|d|^2t^2=s$ is $s$ times an analytic function with value one at zero. Triangulate the facets and integrate in cone coordinates. The vertices vary analytically with $h$, and the expansion is uniform on the compact parameter simplices. This proves \eqref{eq:cap}.

Take the neighborhoods disjoint. At the reference shape the squared distance outside them stays uniformly below its maximum. Appendix~\ref{sec:certificate} gives $|\det W|=1$ for every maximal simplex.

\paragraph{Laplace expansion.}
Set $t=1/q=2/p$. In a fixed small chart the moment has the form
\begin{equation}\label{eq:moment-exp}
 M_{2/t}=t^n\sum_{i=1}^3 a_i(h)^{1/t} A_i(h,t),\qquad
 A_i(h,0)=n!\,a_i(h)^n\sum_{S\in i}\vol D_S(h).
\end{equation}
The amplitudes are smooth from the right at $t=0$. For each hole, insert a smooth cutoff near zero in the deficit $s$ and integrate against the derivative of \eqref{eq:cap}. The change of variable $v=-\log(1-s/a)$ extracts $a^{1/t}$. What remains is $e^{-v/t}v^{n-1}$ times a smooth compactly supported function of $v,h$ with value $na^n\vol D$ at $v=0$.

Now $v=tu$ gives the factor $t^n$, and integrating $e^{-u}u^{n-1}$ gives $(n-1)!$. Exponential decay justifies differentiation to every finite order.

Shrink the chart so that the squared distance on the complement stays uniformly below all three $a_i$. After normalization every fixed-order derivative is exponentially small up to a polynomial in $1/t$. Indeed, on the fixed flag simplices of Section~\ref{sec:general} the squared distance is smooth. A bump function equal to one on the support of each deficit cutoff isolates the corresponding vertex neighborhood. Near the origin a slight reduction of the exponential gap absorbs any fixed powers of logarithms multiplying the radial powers. We can therefore absorb the remainder into $A_3$.

\subsection{The moment minimizer}
Put $\ell_i=\log(a_i/R_0^2)$, $g_i=\nabla\ell_i(0)$ and $H_i=\nabla^2\ell_i(0)$ in the restricted trace chart. The change of coordinates from Appendix~\ref{sec:certificate} preserves linear relations among the gradients. They span a plane $U$ and satisfy a unique normalized positive dependence $\sum_i\alpha_i g_i=0$, $\sum_i\alpha_i=1$.

Along $K=U^\perp$ all three first derivatives vanish. We will therefore need a second-order estimate. For $k\in K$,
\[
 k^TH_i k\ge \|k\|_F^2/n .
\]
Indeed, $a_i$ is the normalized squared length of a vertex in \eqref{eq:dual}. By the estimate for $G$ in Section~\ref{sec:general}, its second derivative along $k$ is at least $a_i\|k\|_F^2/n$. The first derivative vanishes, so dividing by the squared circumradius gives the logarithmic Hessian bound.

\paragraph{The component in the gradient plane.}
The factor $1/t$ in the exponent suggests the scale $h=t(u+v)$ with $u\in U,v\in K$. After removing the common positive factor in \eqref{eq:moment-exp} we minimize
\[
 F(u,v,t)=\sum_i e^{\ell_i(t(u+v))/t}A_i(t(u+v),t).
\]
Taylor's formula extends $F$ smoothly to $t=0$. The limit $\sum_i d_i e^{g_i\cdot u}$, with $d_i=A_i(0,0)>0$, depends only on $u$. It is strictly convex and coercive on $U$ because zero lies inside the triangle of gradients. At the unique minimum $u_0$, the coefficients $d_i e^{g_i\cdot u_0}$ are proportional to the $\alpha_i$. Taking ratios eliminates the common factor and gives
\[
 g_i\cdot u_0-g_3\cdot u_0
 =\log\frac{\alpha_i d_3}{\alpha_3 d_i}\qquad(i=1,2).
\]
The $d_i$ are proportional to the orbit sums of $w_S$. Hence $\sum_i d_i g_i\ne0$ by Proposition~\ref{prop:six-cert}, and $u_0\ne0$.

\paragraph{The orthogonal component.}
Since the limit is independent of $v$, the equation $\nabla_v F=0$ loses all information at $t=0$. We instead solve $\nabla_u F=0$ together with $t^{-1}\nabla_v F=0$. The latter expression extends smoothly to zero, with limit
\[
 \sum_i e^{g_i\cdot u}\,
 \operatorname{proj}_K\bigl(d_i H_i(u+v)+\nabla_h A_i(0,0)\bigr).
\]
At $u=u_0$ the limiting expression is affine in $v$ with positive definite linear part. It has a unique zero $v_0$. The first limiting equation depends only on $u$, so the Jacobian is block triangular with invertible diagonal blocks. Applying the implicit function theorem to extensions of arbitrarily high finite order gives $h_p=t(u_0+v_0)+O(t^2)$, smooth from the right at $t=0$. The analyticity in Theorem~\ref{thm:generic} concerns finite $p$.

For every sufficiently large $p$, $M_p$ is strictly convex on a fixed neighborhood of the covering form. Localization identifies the stationary point as the unique global minimizer. Since $u_0\ne0$ and $u_0\perp v_0$, we have $b=2(u_0+v_0)\ne0$. Projection onto this tangent is strictly monotone for small positive $t$. Only the stabilizer can identify nearby representatives, and it fixes the optimizer. Thus the shapes are pairwise distinct.

\subsection{The uncovered-volume minimizer}
For the uncovered volume, the natural scale is the relative deficit $\sigma=1-r^2/R_0^2$. Set $h=\sigma(u+v)$ with $u\in U$ and $v\in K$. By \eqref{eq:cap}, dividing by $(\sigma R_0^2)^n$ gives
\[
 \sum_i\left(1+\frac{e^{\ell_i(h)}-1}{\sigma}\right)_+^n
         \sum_{S\in i} C_S(a_i(h)-r^2,h).
\]
For negative arguments use the analytic continuation of $C_S$. At $\sigma=0$ the limiting problem is to minimize
\[
 \sum_i d'_i(z_i)_+^n,\qquad d'_i=\sum_{S\in i}\vol D_S(0),\qquad
 z_i=1+g_i\cdot u .
\]
Since the $g_i$ span $U$ and $\sum_i\alpha_i g_i=0$, the vector $z$ ranges over the plane $\sum_i\alpha_i z_i=1$. The unique minimizer on this plane satisfies
\[
 z_i=\frac{(\alpha_i/d'_i)^{1/(n-1)}}
 {\sum_j\alpha_j(\alpha_j/d'_j)^{1/(n-1)}}>0 .
\]
Indeed, $d'_i z_i^{n-1}$ is proportional to $\alpha_i$, so the point is stationary. Convexity and the positive definite Hessian there give uniqueness. The corresponding vector $\bar u\in U$ is nonzero because $d_i=n! R_0^{2n}d'_i$ and $\sum_i d_i g_i\ne0$.

\paragraph{Bounding the smallest limiting excess.}
To pass from the limiting problem to perturbations that can split the orbits, we bound all three $z_i$ away from zero. Each maximal orbit contains $120$ simplices with $|\det W|=1$. If $w_i$ is the weight of one simplex in orbit $i$, both $d_i$ and $d'_i$ are proportional to $w_i$ with constants independent of $i$. Since $n=6$, write
\[
 x_i=\alpha_i/w_i,\qquad y_i=x_i/x_3,\qquad \eta_i=y_i^{1/5},
 \qquad z_i=\frac{\eta_i}{\sum_j\alpha_j\eta_j}.
\]
We can compute $\alpha$ in either chart. Let $v_i$ denote the first two coordinates of gradient row $i$ in Appendix~\ref{sec:certificate} and put
\[
 (\Delta_1,\Delta_2,\Delta_3)=
 \bigl(\det(v_2,v_3),\det(v_3,v_1),\det(v_1,v_2)\bigr).
\]
The projection preserves rank two, so $\alpha_i=\Delta_i/\sum_j\Delta_j$. Each minor is affine in each entry separately. Its extrema on the box of gradient intervals therefore occur at corners, giving the first column below. The last column uses $\eta_i^5=y_i=\Delta_i w_3/(\Delta_3 w_i)$.
\[
\begin{array}{cccc}
\toprule
 i & 10^{12}\Delta_i & \alpha_i & \eta_i\\
\midrule
 1 &[63\,948\,828,64\,003\,796] &(0.1451571,0.1453356)&(0.7572080,0.7574490)\\
 2 &[247\,739\,632,247\,863\,540] &(0.5624308,0.5627438)&(1.1316323,1.1319113)\\
 3 &[128\,643\,090,128\,736\,698] &1-\alpha_1-\alpha_2&1\\
\bottomrule
\end{array}
\]
For the lower bound on $\alpha_i$, use the lower endpoint of $\Delta_i$ in both numerator and denominator and the upper endpoints of the other two minors. Reverse the choices for the upper bound. With superscripts $-,+$ denoting interval endpoints, the bounds on $\eta_i$ for $i=1,2$ follow by comparing fifth powers,
\[
 (\eta_i^-)^5
 <\frac{\Delta_i^- w_3^-}{\Delta_3^+ w_i^+}
 \le y_i\le
 \frac{\Delta_i^+ w_3^+}{\Delta_3^- w_i^-}
 <(\eta_i^+)^5 ,
\]
where $w_j^-$ and $w_j^+$ are the printed weight minus and plus $2$, respectively. The same calculation gives the coarser bounds used in the tangent comparison
\[
 0.2489<y_1<0.2494,\qquad 1.8557<y_2<1.8581,\qquad y_3=1.
\]

Since $\eta_1<1=\eta_3<\eta_2$, the smallest excess is $z_1$. The identity
\[
 \frac1{z_1}=\alpha_1+\frac{1-\alpha_1+\alpha_2(\eta_2-1)}{\eta_1}
\]
shows that $z_1$ increases with $\alpha_1,\eta_1$ and decreases with $\alpha_2,\eta_2$. Substitution of the two opposite corners gives
\begin{equation}\label{eq:z-margin}
 0.72879<\frac{37860400000000}{51949464180087}
 <\min_i z_i=z_1<
 \frac{2705175000000}{3709938445283}<0.72917 .
\end{equation}
The script \texttt{tangent\_bounds.py} verifies these inequalities by rational arithmetic. The estimate concerns the limiting excess at $\sigma=0$. To obtain an explicit interval of positive $\sigma$ we would also need a bound on the remainder.

\paragraph{Stationarity in the fixed space.}
All three arguments of the positive parts stay positive near this solution. Divide the $v$ equation by $\sigma$, just as we divided by the small parameter in the moment problem. The resulting system extends analytically to zero. At $(\bar u,v,0)$ the derivative of the rescaled equation with respect to $v$ is
\[
 \left.\sum_i n d'_i z_i^{n-1} H_i\right|_K\succ0 .
\]
The additional Hessian terms $g_i g_i^T$ annihilate $K$, and the first variation of the amplitude contributes only a term independent of $v$. Hence the limiting equation has a unique solution $\bar v\in K$. The analytic implicit function theorem gives a stationary curve
$k_\sigma=\sigma(\bar u+\bar v)+O(\sigma^2)$ extending analytically through zero.

\paragraph{From stationarity to global optimality.}
Let $Q$ be the determinant-one representative of $k_\sigma$. The remainder in the expansion of the squared circumradius is uniform over the $360$ simplices $S$ in the three maximal orbits. By \eqref{eq:z-margin}, for all sufficiently small $\sigma>0$,
\[
 a_S(k_\sigma)-r^2=\sigma R_0^2\bigl(z_i+O(\sigma)\bigr)>0
 \qquad(S\text{ in orbit }i).
\]
The squared radii in the other five orbits stay strictly below $r^2$. For each sufficiently small $\sigma>0$, these inequalities and the positive excesses above persist under arbitrary determinant-one perturbations near $(Q,r)$, even if an orbit splits. The neighborhood may depend on $\sigma$. Applying \eqref{eq:cap} simplex by simplex gives differentiability there. The averaging argument at the start of this section now gives stationarity on the full determinant-one manifold.

The unnormalized volume $B$ of Section~\ref{sec:general} agrees with the uncovered fraction on this manifold. Its scaling identity extends differentiability to all nearby positive forms, so constrained stationarity gives $\nabla_Q B(Q,r)=cQ^{-1}$. Differentiating $B(sQ,r)=s^nB(Q,r/\sqrt s)$ at $s=1$ yields
\[
 nc=nB(Q,r)-\tfrac r2 B_r(Q,r)>0
\]
because $B>0$ and $B_r\le0$. For any other nearby determinant-one form $Q'$ we have $\tr(Q^{-1}Q')>n$. Convexity of $B$ gives
\[
 B(Q',r)-B(Q,r)\ge c\bigl(\tr(Q^{-1}Q')-n\bigr)>0.
\]
Two neighborhoods enter this argument. Differentiability at $Q$ requires only a neighborhood chosen for each $\sigma$. The convexity inequality holds throughout the fixed neighborhood of Section~\ref{sec:general}. By Lemma~\ref{lem:compact} this larger neighborhood contains every global minimizer for sufficiently small $\sigma$, proving optimality and uniqueness.

\subsection{Uniform separation of the two optimal curves}
Only the components in the gradient plane are needed to distinguish the tangents. To discard the components in $K$, compare the first two squared radii with the third. The logarithms of the ratios give the map
\[
 \Phi(h)=\bigl(\ell_1(h)-\ell_3(h),\,\ell_2(h)-\ell_3(h)\bigr)^T .
\]
With the ratios $y_i$ from the preceding subsection, set
\[
 A=(\log y_i)_{i=1,2},\qquad B_0=(y_i^{1/5}-1)_{i=1,2},
\]
where $A,B_0$ are columns. In particular $y_3=1$. Since $K$ is annihilated by every $g_i$, the limiting equations for $u_0$ and $\bar u$ give
\[
 \Phi(h_p)=t A+O(t^2),\qquad
 \Phi(k_\sigma)=\sigma z_3 B_0+O(\sigma^2),\qquad
 z_3=\left(\sum_j\alpha_j y_j^{1/5}\right)^{-1},\quad t=2/p .
\]
Here $z_i-z_3=z_3(y_i^{1/5}-1)$ uses $n=6$.

Since $\log y_1<0<\log y_2$, the two entrywise ratios of $B_0$ to $A$ are secant slopes of $s\mapsto e^{s/5}$ on opposite sides of zero. Strict convexity makes the slopes distinct. Hence $A$ and $B_0$ are linearly independent, and so are the original tangents. For the separation bound we use the estimate
\[
                  -0.033523<\det[A,B_0]<-0.032349 .
\]
For a rational verification, start with the bounds on $y_1,y_2$ above and enclose their fifth roots by bisection. For $u=(y-1)/(y+1)$ the first $50$ terms of $2\sum_{j\ge0}u^{2j+1}/(2j+1)$ approximate $\log y$ with error at most $2|u|^{101}/(101(1-u^2))$. The script \texttt{tangent\_bounds.py} implements these enclosures.

\paragraph{Separation in the marked trace chart.}
The same enclosures give
\[
 -1.4<A_1<0<A_2<0.63,\qquad
 -0.25<(B_0)_1<0<(B_0)_2<0.14 .
\]
All three fifth roots lie in $(5/7,5/4)$, so the reciprocal $z_3$ of their weighted mean lies in $(0.8,1.4)$. For the matrix $J=[A,-z_3 B_0]$ of the first-order difference we obtain
\[
 \|J\|_F^2<1.4^2+0.63^2+1.4^2(0.25^2+0.14^2)<4,\qquad
 \det J=-z_3\det[A,B_0]>0.8\cdot0.031.
\]
The singular values have product $\det J$, and the larger is at most $\|J\|_F$. Hence the smaller satisfies $s_*>0.0124$. Subtracting the expansions gives
\[
 \|\Phi(h_p)-\Phi(k_\sigma)\|
 \ge s_*\sqrt{t^2+\sigma^2}-O(t^2+\sigma^2)
 \ge \tfrac12 s_*\sqrt{t^2+\sigma^2}
\]
for all sufficiently small positive $t,\sigma$, independently.

To pass from the projected difference to the chart itself, choose a simplex in each active orbit with vertices $v_{ij}\in L_0$, center $c_i$ and barycentric coordinates $\lambda_{ij}$ of $c_i$. For a traceless symmetric direction $H$ in the fixed space,
\[
 D\ell_i(0)[H]=\tr(T_iH),\qquad
 T_i=\frac1{R_0^2}\sum_{j=0}^6\lambda_{ij}
        (v_{ij}-c_i)(v_{ij}-c_i)^T .
\]
To obtain this formula, differentiate the equal squared radii in the metric $(\det Q)^{-1/6}Q$ at $Q=I$. The scale derivative vanishes since $\tr H=0$. Taking the barycentric average cancels the center derivative because $\sum_j\lambda_{ij}(v_{ij}-c_i)=0$. Division by $R_0^2$ gives the logarithmic derivative.

Each $T_i$ is positive semidefinite of trace one, so $\tr(T_i^2)\le1$ and $\tr(T_iT_3)\ge0$. Thus $\|T_i-T_3\|_F\le\sqrt2$. The two rows of $D\Phi(0)$ give operator norm at most $2$ from the Frobenius norm to the Euclidean norm. By continuity $\Phi$ is $3$-Lipschitz on a small ball. Taking both curves in this ball gives
\[
 \|h_p-k_\sigma\|_F
 \ge \tfrac13\|\Phi(h_p)-\Phi(k_\sigma)\|
 \ge \tfrac{s_*}{6}\sqrt{t^2+\sigma^2}
 >0.002\sqrt{t^2+\sigma^2}.
\]
The first-order expansions give the upper bound. The lower bound has an explicit constant, although the neighborhood size remains unspecified. The stabilizer of $L_0$ fixes both minimizers by Theorem~\ref{thm:generic}. Since only this stabilizer can identify nearby representatives, the shapes are nonisometric.

\section{Further questions}
\paragraph{Dimension four.}
How does the minimizer change between $D_4$ at $p=2$ and $A_4^*$ for $p\ge280$? Does a third lattice minimize the moment at any intermediate exponent?

\paragraph{Dimension six.}
Can one give an explicit range of exponents for which the curve in Theorem~\ref{thm:6} is globally optimal? This requires quantitative localization as well as local estimates. Which six-dimensional lattices are universally stationary? The shell conditions of Theorem~\ref{thm:rigid} leave only finitely many candidates up to similarity.

\subsection*{Computational verification}
The scripts \texttt{check\_comparison.py} and \texttt{covering\_bounds.py} verify the explicit comparisons and local covering densities. For stationarity, \texttt{jet2.py} and \texttt{check\_sparse.py} check the test lengths. The script \texttt{check\_two\_orders.py} verifies the conorm identities and prism moments in Theorem~\ref{th:order2station}, while \texttt{tight4.py} and \texttt{check\_five.py} check the calculations in dimensions four and five.

In dimension six, \texttt{verify-six.py} checks the local data in Appendix~\ref{sec:certificate}. An independent calculation in \texttt{six\_direct.py} verifies the triangulation by empty spheres. The script \texttt{tangent\_bounds.py} checks the two-sided estimate \eqref{eq:z-margin} and the separation of the tangents. We rely on the cited global covering classifications and the count of strongly eutactic classes in dimension five.

\subsection*{AI disclosure}
The author used ChatGPT (OpenAI) to formulate and refine results, develop and check proofs, write verification code, review the literature, and draft and edit the paper. This assistance included the two-order stationarity test and the six-dimensional asymptotic analysis. The author is responsible for the mathematical claims, computations and references.

\appendix
\section{Certificate for the six-dimensional gradients}\label{sec:certificate}

We compute the logarithmic gradients of the normalized squared circumradii, one per Delaunay orbit. Interval bounds leave three possible maximizing orbits. Optimality forces all three to attain the maximum.

In the notation and scaling of Garber \cite[pp.~7, 9, 33]{Garber}, put
$E=Q_{E_6^*}$ and
\[
 Q(x,y,z)=E+xR_2+yR_3+zR_4,\qquad Q_* = Q(x_*,y_*,z_*)=Q_6^c .
\]
Let $Q_*$ represent the Vallentin covering lattice before volume normalization. We use Garber's covering theorem and the location of $Q_*$ inside a secondary cone whose Delaunay triangulation refines the tessellation for $E$ \cite[Sections~3 and 10]{Garber}. Integer arithmetic and rational bounds avoid working in the number field of $x_*$.

For a Delaunay simplex $S$ let $r_S^2$ denote its squared circumradius
in the metric $Q$, and set
\[
 g_S=\left.\nabla_{x,y,z}\log\bigl((\det Q)^{-1/6}r_S^2\bigr)\right|_{Q_*},
 \qquad w_S=\left(\prod_{i=0}^6\lambda_i\right)^{-1},
\]
where $\lambda_i$ are the barycentric coordinates of the circumcenter at $Q_*$. Count simplices modulo translations, retaining both members of each opposite pair.

\begin{proposition}\label{prop:six-cert}
For some subgroup of the automorphism group of $Q_*$, the space of invariant symmetric forms is $\operatorname{span}(E,R_2,R_3,R_4)$. Up to scale, $(x,y,z)$ give local coordinates. The simplices of maximal circumradius form three subgroup orbits of $120$ simplices each, all with interior circumcenters.

The three orbit gradients have rank two. Their convex hull contains the origin in its relative interior, so some positive weights give zero mean. For the moment weights $w_S$ the mean has third coordinate satisfying
\[
 -0.02246
 <\frac{\sum_{S} w_S (g_S)_3}{\sum_{S} w_S}
 <-0.02245 ,
\]
where both sums are over the simplices of maximal circumradius.
\end{proposition}

\begin{proof}
\emph{Invariant forms.} Let $u_i$ be the transposes of the four rows of
\[
 \begin{pmatrix}
 0&0&1&-1&0&0\\
 0&1&-1&0&-1&0\\
 1&-1&0&0&2&-1\\
 0&1&-1&-1&-1&2
 \end{pmatrix}.
\]
Put $a_i=Eu_i/3$ and $s_i=I-u_i a_i^T$. Direct multiplication gives
$a_i\in\mathbb Z^6$, and the matrix $(a_i^Tu_j)_{i,j=1}^4$
has diagonal $2$, adjacent entries $-1$, and zeros elsewhere.
For each $B\in\{E,R_2,R_3,R_4\}$ one has
$2Bu_i=(u_i^TBu_i)a_i$.
Thus the $s_i$ are integral involutions preserving all four forms.
Take the subgroup generated by the $s_i$ and $-I$.

For any invariant symmetric form $B$, reflection symmetry makes $u_i$
orthogonal to $\ker a_i^T$ under $B$, so $Bu_i=b_i a_i$.
Symmetry on adjacent pairs gives $b_1=b_2=b_3=b_4$.
Subtracting $(b_1/3)E$ leaves a form annihilating the span of the four independent $u_i$ in either argument. It descends to a two-dimensional quotient, so the invariant space has dimension at most $1+3=4$. The four forms are independent already on entries $(1,1),(1,2),(2,2),(3,3)$. Near $Q_*$ we normalize the coefficient of $E$ to one.

\emph{Enumeration.} Write $B[v]=v^TBv$. List all $v\in\{-3,\ldots,3\}^6$
with $E[v]=18$ and group them by residue modulo $3$. The box suffices
because $v_j^2\le (E^{-1})_{jj}E[v]=12$. This gives $80$ nonzero classes
of nine points each, all satisfying $Ev\equiv0\bmod 3$.
For any such $v$ and any integral $k$, $E[v+3k]$ is a positive
multiple of $18$ because $E$ is even. Thus the points $v/3$ in each class are exactly the sites on an empty
sphere of squared radius $2$ for $E$, expressed relative to its center. The classes are distinct modulo translations
and exhaust the $80$ free sums of three triangles from
\cite[Section~3.1]{Garber}. Within a class the other two points of
the triangle containing $v$ are characterized by $E[v-v']=54$.
Each triple has sum zero.

In each class one triangle $T$ uniquely minimizes $\sum_{v\in T}Q_*[v]$. Include all three of its vertices and two vertices from each of the other triangles. The $3\cdot3$ choices give precisely the nine simplices refining the free sum.

Lift the vertices to heights $Q_*[v/3]$. At the common centroid, the interpolant through the seven selected points equals the complete triangle's mean height. Both omitted vertices lie strictly above it because their triangles have greater mean heights. Conversely, seven vertices include a complete triangle. Two complete triangles are affinely dependent, so a lower simplex contains exactly one. The same comparison forces it to have least mean height.

Subtract one vertex and divide the integer differences by three.
Every resulting edge matrix has determinant $\pm1$. Applying the
generators above and subtracting the lexicographically first vertex
after each step partitions the $720$ simplices into eight orbits.

\emph{Gradients.} For one representative of each orbit, let the rows
of $W$ be the six edges from the chosen origin. Put
\[
 K=WQ_*W^T,\quad h=\tfrac12\operatorname{diag}K,\quad b=K^{-1}h,\quad
 \lambda=(1-\textstyle\sum_i b_i,b_1,\ldots,b_6).
\]
The circumcenter in these edge coordinates is $b$, and $r_S^2=h^Tb$.
For $B=WR_jW^T$ with $j=2,3,4$, differentiation gives
\[
 (g_S)_{j-1}=
 \frac{(\operatorname{diag}B)^Tb-b^TBb}{h^Tb}
 -\frac{\operatorname{tr}(K^{-1}B)}6 .
\]
The last term follows from $\det K=\det Q_*$. Radius, gradient and weight are constant on each orbit, and $\lambda$ varies only by permutation.

Five orbits have $r_S^2<3.625$. Each of the other three contains $120$
simplices with positive $\lambda_i$ and $3.6399<r_S^2<3.6400$. The table gives their
gradient coordinates with errors below $10^{-6}$ and weights with errors below $2$.
\[
\begin{array}{crrrr}
\toprule
 \text{Orbit}&(g_S)_1&(g_S)_2&(g_S)_3&w_S\\
\midrule
 1&-0.014471& 0.026166&-0.053593&3\,474\,050\\
 2&-0.003373&-0.002794& 0.011521&1\,805\,295\\
 3& 0.013689&-0.007628& 0.004458&1\,740\,936\\
\bottomrule
\end{array}
\]
The script \texttt{verify-six.py} checks that each of Garber's three defining polynomials changes sign across its interval of radius $10^{-16}$ centered at the corresponding entry of
\[
 (0.1526632848049188,\quad 0.3288474061128059,\quad 0.1382749123683778).
\]
These intervals lie within the isolating intervals of \cite[Section~10]{Garber}. The script enumerates with integers and rounds heights, cofactor inverses and bounds outward on $10^{-28}\mathbb Z$. It checks the determinant intervals and weighted mean before rounding the table. The mean's third coordinate lies in $[-0.02245290,-0.02245289]$.

\emph{Independent triangulation check.} We certify completeness by checking emptiness and volume. The script \texttt{six\_direct.py} lists eight representative edge matrices, checks the root counts in the stated intervals and verifies strict emptiness throughout the parameter box. For a representative with one vertex at zero and edge rows $W$, put
\[
 d_Q=W^{-1}\diag(WQW^T)=2Qc_Q,\qquad r_Q^2=\tfrac14 d_Q^T Q^{-1}d_Q ,
\]
where $c_Q$ is the circumcenter. Since $d_Q$ is linear in $Q$, the
squared radius is convex. Evaluating it at the eight corners gives
$r_Q^2<4$ throughout. The three $R_j$ are positive semidefinite and
the parameters are positive, so $Q\succeq E$. Any competing site $k$
on or inside the sphere satisfies $\|k\|_Q\le 2r_Q$, whence
\[
 |k_i|\le 2r_Q\sqrt{(E^{-1})_{ii}}=2r_Q\sqrt{2/3}<4 .
\]
At the midpoint the script minimizes $k^TQk-k^Td_Q$ over nonvertices $k\in\{-3,\ldots,3\}^6$ for each representative. By linearity in the parameters it suffices to subtract the uniform error bound
\[
 10^{-16}\sum_{j=2}^4\left(9\sum_{a,b}|(R_j)_{ab}|+
                           3\sum_a|(d_{R_j})_a|\right),
 \qquad d_{R_j}=W^{-1}\diag(WR_j W^T).
\]
Indeed, the $j$th form has coefficient $k^TR_jk-k^Td_{R_j}$ with $|k_a|\le3$. The unnormalized metric thus gives a lower bound of $0.5818763943463160>0.58187639$ throughout the box.

The eight orbits are disjoint modulo translations, four of size $120$ and four of size $60$. By unimodularity each Delaunay simplex has coordinate volume $1/720$. Their interiors are disjoint and their volumes sum to one, proving completeness.

\emph{Exact equality of the three maximal radii.} To resolve the overlapping radius intervals, let $v_i$ denote the first two gradient coordinates of orbit $i$. All three determinants
$\det(v_1,v_2),\det(v_2,v_3),\det(v_3,v_1)$ exceed $0.00006$.
Inside the secondary cone the normalized squared covering radius is
the maximum of finitely many smooth normalized squared circumradii. Optimality of $Q_*$ puts
$0$ in the convex hull of the active logarithmic gradients. Otherwise
strict separation would give a direction decreasing every active function.

Thus no one or two projected gradients have the origin in their convex hull. All three orbits must be active, each with positive weight. This dependence gives rank at most two, and the nonzero determinants give rank at least two. The origin lies in the relative interior of the convex hull.
\end{proof}

\par\begingroup
\small
\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{%
  \originalbibliography{#1}%
  \addcontentsline{toc}{section}{References}%
  \raggedright
  \interlinepenalty=10000
  \setlength{\itemsep}{3pt}%
  \setlength{\parskip}{0pt}%
}

% Bibliography formatted with the BibTeX alpha style.

\endgroup
\end{document}